\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Joint limits and large values of Rademacher multiplicative sums}
\newcommand{\TitleLines}{Joint limits and large values of\\[.12em] Rademacher multiplicative sums}
\newcommand{\ShortTitle}{Rademacher multiplicative sums}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\prm}{P^{+}}
\newcommand{\Flt}{\mathcal F}
\newcommand{\Ord}{\mathcal R}
\newcommand{\Ext}{\mathcal E}
\newcommand{\Wt}{\mathcal A}
\newcommand{\St}{\mathcal S}
\newcommand{\Cc}{\mathcal C}
\newcommand{\bZ}{\mathcal Z}

\newcommand{\Ph}{\Phi}
\newcommand{\wh}{\widehat}
\newcommand{\dt}{\,dt}

\newcommand{\rk}{\mathsf R}
\newcommand{\spn}{\mathsf S}

\newcommand{\toP}{\xrightarrow{\PP}}

\newcommand{\QF}{\mathcal Q}

\newcommand{\Tail}{\mathcal P}
\newcommand{\ES}{\mathsf E}
\newcommand{\AS}{\mathsf A}
\newcommand{\lmin}{\mathcal T}
\begin{document}
\frontmatterRMF
\begin{abstract}
Let \(f\) be completely multiplicative with independent fair signs at
the primes. The partial sums of \(f\) and of \(\mu^2 f\) have markedly
different second moments. At their typical scale
\(\sqrt X/(\log\log X)^{1/4}\) we obtain joint stable convergence to
a pair of conditionally Gaussian processes. We include the sums of
\(\mu^2(n) f(n)/\sqrt n\) with the corresponding normalization.
All three limits use one random spectral measure. We construct it
by comparing Euler products at two cutoffs to the critical
Steinhaus measure of Gorodetsky and Wong. For real signs the covariance
contains an extra term depending on the sum of the frequencies.
Near zero this term gives the additional decay needed to integrate
the pole contributed by the squares. A maximal inequality on geometric
grids yields convergence in every H\"older exponent below one half,
locally away from time zero for the weighted sums. The same argument
gives a functional version of the Steinhaus limit. For the two sums affected
by the pole we prove two-sided tail bounds. At a multiple
\(\lambda\) of the typical scale the probability has order
\(1/\lambda\) up to \((\log X)^{1/2-\epsilon}\).
At \(\lambda=\sqrt{\log X}\) it is larger by a factor
\((\log\log X)^{1/8}\). We give the transition profile up to
\((\log X)^{3/2-\epsilon}\), recover the uniform
moment estimates of Atherfold, Gerspach and Hamdan and describe
the paths conditioned on a large value.
\end{abstract}
\begingroup\small\linespread{.94}\selectfont
\tableofcontents
\endgroup
\section{What changes when the squares are kept?}\label{sec:opening}

Give each prime \(p\) an independent sign \(f(p)\) with probabilities
\(1/2,1/2\), and set \(f(mn)=f(m)f(n)\). With \(\mu\) the M\"obius
function, put \(g=\mu^2 f\) and
\[
 R(x)=\sum_{d\le x}g(d),\qquad E(x)=\sum_{n\le x}f(n),\qquad
 A(x)=\sum_{d\le x}\frac{g(d)}{\sqrt d}.
\]
In \(E(x)\) every term \(d,4d,9d,\ldots\) with \(d\) squarefree
has the same sign. Consequently
\begin{equation}\label{eq:squares}
 E(x)=\sum_{d\le x} g(d)\left\lfloor\sqrt{x/d}\right\rfloor
     =\sqrt x A(x)-\sum_{d\le x}g(d)\{\sqrt{x/d}\}.
\end{equation}
Orthogonality on the squarefree integers gives
\[
 \EE R(x)^2\sim c_* x,\qquad
 \EE E(x)^2\sim c_* x\log x,\qquad
 \EE(E(x)-\sqrt x A(x))^2\le x,\qquad c_*=\frac{6}{\pi^2}.
\]
For the middle estimate replace the squared floor by \(x/d\),
at a total cost \(O(x)\). Here and below logarithms are natural
and \(\sim\) denotes a ratio tending to one.

The last inequality might suggest dropping the fractional parts
when looking for a limit law. We shall see that they survive at
the scale of typical fluctuations. In fact all three terms in the
last equality of \eqref{eq:squares} have nondegenerate limits on
dividing by \(\sqrt x/(\log\log x)^{1/4}\). No deterministic centring
is made. In particular \(\EE E(x)=\lfloor\sqrt x\rfloor\) is larger
than this scale.

\subsection{One spectral measure for three sums}

Put \(B_x=(\log\log x)^{1/4}\) for \(x\ge e^e\). At \(y\ge e^e\)
write
\[
 F_y(s)=\prod_{p\le y}(1+f(p)p^{-s}),\qquad
 \sigma_y(u)=\tfrac12+\frac{u}{2\log y},\qquad s_v=\tfrac12+iv,
\]
and introduce the random measures
\begin{equation}\label{eq:measure}
 \nu_{y,u}(dv)=B_y^2
    \frac{|F_y(\sigma_y(u)+iv)|^2}
         {\EE|F_y(\sigma_y(u)+iv)|^2}\,dv.
\end{equation}
The denominator is \(\prod_{p\le y}(1+p^{-2\sigma_y(u)})\).
The parameter \(u\) will allow us to identify a measure in a
second variable, the logarithm of the size of the integers in a sum.

\begin{thm}\label{th:nu}
There is a random even Radon measure \(\nu\), measurable with
respect to the prime signs, such that for every fixed \(u\in\R\),
\(\nu_{y,u}\to\nu\) vaguely in probability as \(y\to\infty\).
Almost surely it has full support, has no atoms and satisfies
\[
 \int_{0<|v|\le1}\frac{\nu(dv)}{v^2}
       +\int_{|v|>1}\frac{\log^2(2+|v|)}{v^2}\nu(dv)<\infty.
\]
Every nonempty open interval has infinite expected mass.
\end{thm}

We first prove the assertion for \(u\ge0\). A holomorphic
extension in Section~\ref{sec:nearby} supplies negative shifts
and gives the correlations between two product values separated
by a bounded multiple of \(1/\log y\). It also describes the
critical mass of the differentiated product.

For a function \(K\) with \(K(-v)=\overline{K(v)}\), let
\(\bZ(K)\) denote a centred real Gaussian linear functional
conditionally on the prime signs, with conditional covariance
\begin{equation}\label{eq:inner}
 \QF(K,H)=\frac{c_*}{2\pi}\int_{\R}K(v)\overline{H(v)}\,\nu(dv).
\end{equation}
This is real by symmetry. We use only square integrable functions
for this measure. Such a process on an extension of the original
space can be obtained on any countable list by successive Gaussian
orthogonalization, using independent standard normals. The path
assertion below supplies continuous versions from rational times.

For \(t>0\) the three functions of interest are
\begin{equation}\label{eq:kernels}
 K_{R,t}(v)=\frac{t^{s_v}}{s_v},\qquad
 K_{E,t}(v)=\frac{t^{s_v}\zeta(2s_v)}{s_v},\qquad
 K_{A,t}(v)=\frac{t^{iv}}{iv}.
\end{equation}
Values at \(v=0\) may be specified arbitrarily.
The elementary bound \(\zeta(1+2iv)\ll\log(2+|v|)\) for
\(|v|\ge1\) and Theorem~\ref{th:nu} give the required integrability.
Put \(K_{R,0}=K_{E,0}=0\).

\subsection{The limit law}

For \(0<\alpha<1\) use the separable space \(\Cc^\alpha(I)\),
the closure of piecewise linear functions on a compact interval
\(I\) under the norm
\[
 \|z\|_\alpha=\sup_I|z|+
           \sup_{s\ne t\in I}\frac{|z(t)-z(s)|}{|t-s|^\alpha}.
\]
The space \(\Cc^0(I)\) uses just the uniform norm. In each
process below interpolate linearly between consecutive points of
\(X^{-1}\Z_{\ge0}\). Stable convergence means joint convergence in
distribution with every bounded random variable measurable with
respect to the underlying prime variables.

\begin{thm}\label{th:signs}
For \(0<a<T<\infty\) and \(0\le\alpha<1/2\), the processes
\begin{equation}\label{eq:processes}
 \Ord_X(t)=\frac{B_X}{\sqrt X}R(tX),\qquad
 \Ext_X(t)=\frac{B_X}{\sqrt X}E(tX),\qquad
 \Wt_X(t)=B_X A(tX)
\end{equation}
converge jointly and stably to
\(\bZ(K_{R,t}),\bZ(K_{E,t}),\bZ(K_{A,t})\), respectively.
The first two coordinates use \(\Cc^\alpha([0,T])\), the last
uses \(\Cc^\alpha([a,T])\). The moments of the individual norms
converge to finite limits for every positive order below two in
the first coordinate and below one in the other two.
\end{thm}

For instance the limiting variance conditional on the signs of
\(\Ext_X(1)-\Wt_X(1)\) is given by the squared norm in
\eqref{eq:inner} of
\[
             \frac{\zeta(1+2iv)}{1/2+iv}-\frac1{iv}.
\]
The pole cancels, leaving the value \(2\gamma_{\rm E}-2\) by
continuity at zero, with \(\gamma_{\rm E}\) Euler's constant.
Thus the variance is strictly positive by full support.
It has infinite expectation by Theorem~\ref{th:nu}. The same
is true of the conditional variances for all individual coordinates
at positive times. In particular these are genuine variance mixtures.

\subsection{Tails at finite height}

The convergence just stated concerns fixed levels. To ask how
far the limiting tail persists, put
\[
  \ell=\log\log X,\qquad
  \ES_X=\frac{B_X}{\sqrt X}E(X),\qquad \AS_X=B_X A(X).
\]
Here and in tail or moment formulas for these two variables
we use the actual sums, without interpolation.
Write \(Z_X\) for either \(\ES_X\) or \(\AS_X\).
For \(1\le\lambda\le(\log X)^{1/2-\epsilon}\) we will show
\begin{equation}\label{eq:firsttail}
                 \PP(|Z_X|>\lambda)\asymp_\epsilon\lambda^{-1}.
\end{equation}
This supplies the lower bound suggested after
\cite[Corollary 1.3]{AGH} by Atherfold, Gerspach and Hamdan
in this range, and removes the logarithmic loss from their
upper bound there. The scale of the first change can be seen
by looking at the ratio of this probability to \(1/\lambda\).
At \(\lambda=\sqrt{\log X}\) the ratio is of order \(\ell^{1/8}\).
At \(\lambda=(\log X)^c\) with \(1/2<c<3/2\) fixed it decays
as a negative power of \(\log X\), up to a power of \(\ell\).

For the full statement put \(b=\log\lambda\) and define
\begin{equation}\label{eq:profile}
 \Tail_\ell(b)=
 \begin{cases}
  e^{-b}\left(\dfrac{\ell}{\ell-2b+\sqrt\ell}\right)^{1/4},
                                                  &0\le b\le\ell/2,\\[6pt]
  e^{-b-(b-\ell/2)^2/(2\ell)}
                \ell^{a-1/2}D^{1-a}, & b\ge\ell/2,
 \end{cases}
\end{equation}
where on the second line we put
\[
           a=\frac{b/\ell+1/2}{4},\qquad
           D=\frac{\ell}{b-\ell/2+\sqrt\ell}.
\]
The two formulas agree at the join.

\begin{thm}\label{th:tail}
For \(0<\epsilon<1/4\), uniformly in \(0\le b\le(3/2-\epsilon)\ell\)
as \(X\to\infty\),
\[
                  \PP(|Z_X|>e^b)\asymp_\epsilon\Tail_\ell(b).
\]
Each of the two limiting variables at \(t=1\) in
Theorem~\ref{th:signs} corresponding to \(Z_X\) has absolute tail
of order \(1/\lambda\) for all \(\lambda\ge1\).
\end{thm}

For instance, on removing the factor \(B_X\), this gives for
\(1/2<c<3/2\) fixed
\[
       \PP\big(|E(X)|>\sqrt X(\log X)^c\big)
           \asymp_c \ell^{-1/2}(\log X)^{-(c+1/2)^2/2}.
\]
Indeed \(b=c\ell+\frac14\log\ell\) in the theorem.
The power of \(\ell\) from translating the exponent cancels
\(\ell^a\). This illustrates why one must keep track of the
normalization even within an order estimate.

\begin{thm}[Atherfold, Gerspach and Hamdan]\label{th:power}
For \(0\le r\le2\) put \(Y=\min(\ell,1/|1-r|)\), with \(Y=\ell\)
at \(r=1\). Uniformly for these \(r\) as \(X\to\infty\),
\[
 \EE |Z_X|^r\asymp
   \begin{cases}
      Y, &0\le r\le1,\\
      Y^{3/4}\ell^{r/4}(\log X)^{r(r-1)/2},&1\le r\le2 .
   \end{cases}
\]
We take zeroth powers to be one.
\end{thm}

The uniform two-sided estimates are stated in
\cite[Appendix D, p.~47]{AGH} and formalised in \cite{AGHLean}
(\texttt{bound\_1\_3\_extended} and \texttt{bound\_1\_3\_weighted}).
The conversion is \(r=2q\), followed by multiplication by \(B_X^r\).
Theorems 1.1 and 1.2 of \cite{AGH} state the orders for fixed
\(q\), and (1.3) and (5.3) give uniform upper bounds.
We include a different proof to show how the level probabilities
give the lower estimates around \(r=1\).

\subsection{Paths under a large deviation}

\begin{thm}\label{th:maximum}
For \(1\le r\le2\), uniformly in \(r\),
\[
 \EE\max_{0\le x\le X}|E(x)|^r
               \sim \EE|E(X)|^r .
\]
In particular the maximal second moment is asymptotic to
\(c_* X\log X\).

With \(a,T,\alpha\) as in Theorem~\ref{th:signs}, let
\(\lambda\to\infty\), \(\lambda\le(\log X)^{3/2-\epsilon}\)
for fixed \(0<\epsilon<1/4\).
Conditionally on \(|Z_X|>\lambda\), in the spaces of that theorem,
\[
 \frac{1}{Z_X}\big(\Ord_X(t),\Ext_X(t),\Wt_X(t)\big)
             \ \longrightarrow\ (0,\sqrt t,1)
                         \quad\text{in probability}.
\]
\end{thm}

Thus the fractional parts in \eqref{eq:squares} survive at
a fixed level and disappear in comparison with a large endpoint.
The proof gives a maximal estimate on the difference after
matching the square root terms, without a logarithmic loss
in its second moment.

\subsection{The complex model}

Let \(z(p)\) be independent uniform phases on the unit circle and
extend \(z\) completely multiplicatively. Use \(m\) for the limit in
\cite[Theorem 1.1]{GW}, obtained as in \eqref{eq:measure} with
\[
                  D_y(s)=\prod_{p\le y}(1-z(p)p^{-s})^{-1}
\]
in place of \(F_y(s)\). We use the convergence in probability to
the same measure for every fixed \(u\ge0\) in that theorem.

\begin{thm}\label{th:steinhaus}
With the same conventions on \(T,\alpha\), the process
\[
                  \St_X(t)=\frac{B_X}{\sqrt X}\sum_{n\le tX}z(n)
\]
converges stably in \(\Cc^\alpha([0,T])\) to a conditionally
centred circular complex Gaussian process \(Z\) with
\[
  \EE[Z(t)\overline{Z(w)}\mid z]
       =\frac1{2\pi}\int K_{R,t}(v)\overline{K_{R,w}(v)}\,m(dv),
       \qquad
  \EE[Z(t)Z(w)\mid z]=0.
\]
Moments of the norm converge for every positive order below two.
\end{thm}

Indeed the finite-dimensional part of Theorem~\ref{th:steinhaus}
is precisely the step-function result \cite[Theorem 4.1]{GW}
applied to complex linear combinations of initial intervals.
Taking real parts and polarizing gives the displayed covariances.
If the step function has zero \(L^2\) norm, only finitely many
endpoints can contribute and their normalized sum vanishes.
A standard complex normal has second absolute moment one here.
Our task in this case is to control the paths.

\subsection{Earlier work and the route to the proof}

Harper \cite[Theorems 1 and 2]{Har} determined the low moments of
\(R(x)\) and of the Steinhaus sum. After Corollary 1, on p.~10,
he asked for the law at the typical scale. Gorodetsky and Wong
\cite{GW} identified the Steinhaus distribution using critical
multiplicative chaos and a martingale central limit theorem.
For signs they had obtained a stable Gaussian mixture for a
class of multiplicative weights in the range \(0<\theta<1/2\)
of their prime second-moment parameter \cite[Theorem 1.3]{GWM}.
The unweighted signs have \(\theta=1\). See also
\cite[\S1 and Theorem 2.11]{Haf} on possible normalizations.
Theorem~\ref{th:signs} answers the distribution question for
\(R(x)\). In particular, division of \(R(x)\) by a positive
\(o(\sqrt x/B_x)\) cannot give a tight family, since the limit
at the typical scale has no atom at zero.

We follow the use in \cite{GW} of
the largest two primes and of the Dickman function for the bracket
of a truncated martingale. Their critical measure theorem is the
input for the passage to real signs. Hu, Kim and Kriechbaum
\cite{HKK} treat a broad class of twisted Steinhaus products.
Their Remark 2.5 discusses the difficulty caused by the evenness
of the real field.

For complete signs, Atherfold, Gerspach and Hamdan
\cite[Theorems 1.1 and 1.2]{AGH} determined the orders of the
low moments of \(E(x)/\sqrt x\) and \(A(x)\), including the
transition at the first absolute moment. For example their order
at that point is \((\log\log x)^{3/4}\). Their analysis in \cite[(1.10), \S\S1.2--1.3]{AGH}
already singles out the two cosines in the covariance, the
singularity at zero and the branching random walk with a
distinguished path of drift \(-1/2\). We exploit this structure
by comparing truncated masses on separated intervals at once.
For almost sure bounds see \cite[Theorem 1.1]{Ver},
\cite[Theorems 1--3]{Ath} and \cite[Theorem 1.1]{GouXu}.
The short intervals of \cite{HSX,ZZ} have length \(o(X)\).
Our limits retain times separated by a fixed fraction of \(X\).

Here is why real signs produce two effects in our argument.
In the linear part of the logarithm of \(|F_y|^2\), the covariance
at \(v,w\) contains \(\cos((v+w)\log p)\) as well as
\(\cos((v-w)\log p)\). On compact subintervals of positive
frequencies the tail of the first sum, weighted by \(1/p\),
is uniformly small. This permits a comparison of \emph{two}
cutoffs simultaneously, giving convergence in probability. Near
zero that same term is large and positive. In a fractional
moment it reduces the mass of a short interval, just enough
for the two singular functions in \eqref{eq:kernels}.

Sections~\ref{sec:comp} and~\ref{sec:measure} make the comparison
and construct \(\nu\). Section~\ref{sec:weights} gives the Mellin
estimates for the three weights. When all the primes are small
we first remove the term in \(\sqrt x\) in each singular weight
and integrate to the left of the pole. When identifying the
limiting variance we integrate the original weights to the right.
Sections~\ref{sec:prime}--\ref{sec:bracket} justify the truncation
and the martingale limit. For the paths we subtract successive
values after matching their square root terms. The two singular
weights then admit estimates up to the second moment.
Sections~\ref{sec:path} and~\ref{sec:max} give the maximal bounds
and the functional limits.

For the tails the main contribution comes from a neighbourhood
of frequency zero. The relevant statistic is a variance truncated
at the square of the required level. On annuli of radii \(e^{-k}\)
we compare this statistic with one driven by a common Brownian
motion up to time \(\ell\). The most likely time of a passage
to level \(b\) for Brownian motion with drift \(-1/2\) is near
\(2b\). At \(2b=\ell\) this time meets the end of the available
range. Sections~\ref{sec:profile} and~\ref{sec:annuli} quantify
this effect. Section~\ref{sec:tails} passes from truncated spectral
integrals to probabilities for the sums, using primes above
\(X^{2/3}\) for the lower bound. Section~\ref{sec:powers}
treats moments and conditioning.

\section{Comparing products at several cutoffs}\label{sec:comp}

We shall compare two laws by changing the distribution at every prime
with the same probability. This allows us to sum a covariance
difference before taking its absolute value. A termwise absolute
bound would lose the cancellation at positive frequencies.

\subsection{A comparison for masses}

Let \(D\) be a finite disjoint union of compact intervals, with a
nonzero finite positive measure \(\lambda\). For each index \(p\) in a
finite set let \(W_{p,0}\) and \(W_{p,1}\) be two laws of positive
random functions on \(D\), measurable jointly, of pointwise mean one.
Indices are usually primes. A missing factor is the function
one. Assume there are numbers \(0\le \delta_p\le1\) such that,
with absolute constants, the two factors satisfy
\[
 W_{p,i}=1+L_{p,i}+O(\delta_p^2),\qquad
 |L_{p,i}|\ll \delta_p,\qquad
 0<c\le W_{p,i}\le C .
\]
For prime products we take \(\delta_p=p^{-b}\) with a fixed
\(b>1/3\).
Define
\[
 K(v,w)=\sum_p\EE\{L_{p,1}(v)L_{p,1}(w)
                     -L_{p,0}(v)L_{p,0}(w)\},\qquad
 \eta=\sum_p \delta_p^3.
\]
Each factor has a joint law on all coordinates of \(D\).
The factors are independent across indices.
Write \(M_i=\lambda\prod_p W_{p,i}\) for the corresponding random
measures, \(A_i=M_i(D)\).

\begin{lem}\label{lem:compare}
For \(0<q<1\), if \(K\ge k\) pointwise then
\begin{equation}\label{eq:comp}
 \EE A_1^q\le
    \exp\{-q(1-q)k/2+O(\eta)\}\EE A_0^q .
\end{equation}
The error is uniform in \(q\). Put \(\Ph(t)=t/(1+t)\) for \(t\ge0\).
If \(\sup|K|\le\delta\), then for every \(b_0>0\),
\begin{equation}\label{eq:truncatecomp}
 \EE \Ph(A_1/b_0)=\exp\{O(\delta+\eta)\}\EE\Ph(A_0/b_0),
\end{equation}
and
\begin{equation}\label{eq:comp2}
           |\EE H(M_1)-\EE H(M_0)|\ll_H\delta+\eta
\end{equation}
for either of the following functionals.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \(H\) is a bounded function with bounded continuous derivatives
 through order three of the logarithms of a fixed number of
 masses \(\int h_i\,dM\). The tests are measurable, bounded, nonnegative and have
 positive \(\lambda\)-integrals.
 \item \(H(M)=\iint\psi(v,w)\,M(dv)M(dw)/M(D)^2\) with
 measurable \(\psi\) satisfying \(|\psi|\le1\).
\end{enumerate}
The constants are independent of the tests in \textup{(i)}, for
fixed derivative bounds and number of masses, and of \(\psi\) in
\textup{(ii)}.
\end{lem}
\begin{proof}
Choose law 1 independently at each index with probability
\(\theta\), and law 0 otherwise. Write \(M\) for the mixed product
and \(M^{(p)}\) for the same measure with factor \(p\) omitted. In the
derivative of \(\EE H(M)\) with respect to \(\theta\) the summand
at \(p\) is
\begin{equation}\label{eq:deriv}
 \EE\{H(W_{p,1}M^{(p)})-H(W_{p,0}M^{(p)})\},
\end{equation}
using fresh factors independent of \(M^{(p)}\). This follows by
differentiating a finite product of mixture laws.

First take \(H(M)=M(D)^q\) and set \(A=M(D)\). Taylor expand at
\(M^{(p)}(D)\). The linear term averages to zero conditionally on
\(M^{(p)}\) by the exact mean. In the quadratic term we may replace
\(W_{p,i}-1\) by \(L_{p,i}\), at cost
\(O(\delta_p^3\EE A^q)\). This also bounds the cubic remainder, since
the relative change is \(O(\delta_p)\) and the mass on the intervening
segment is comparable to \(A\). In the resulting quadratic integral
replace the two copies of \(M^{(p)}\) by \(M\) and its prefactor
\(M^{(p)}(D)^{q-2}\) by \(A^{q-2}\). The relative changes in these
weights are \(O(\delta_p)\), and the quadratic kernel is bounded by
\(O(\delta_p^2)\). Thus
\[
 \frac{d}{d\theta}\EE A^q
   =\frac{q(q-1)}2\EE\left[A^{q-2}\iint K\,dM\,dM\right]
                      +O(\eta\EE A^q).
\]
The lower bound on \(K\) gives an upper bound on the logarithmic
derivative. Integrate from zero to one.

For \eqref{eq:truncatecomp} take \(b_0=1\) by scaling \(\lambda\).
The same differentiation applies with \(\Ph''(A)\) in place of
\(q(q-1)A^{q-2}\). Indeed
\(t^j|\Ph^{(j)}(t)|\ll\Ph(t)\) for \(1\le j\le3\), and \(\Ph\)
at comparable arguments has comparable values. This controls
both the cubic remainder and the cost of restoring the factor
in the second derivative. The absolute logarithmic derivative
of \(\EE\Ph(A)\) is therefore \(O(\delta+\eta)\).

For \textup{(i)} use the relative changes
\(\int(W_{p,i}-1)h_j\,dM^{(p)}/\int h_j\,dM^{(p)}\) in the separate
masses. Taylor expansion in these changes has bounded derivatives
through order three throughout the segment. After taking conditional
expectation, the quadratic term uses products of the probability
measures proportional to \(h_j M^{(p)}\). They change by \(O(\delta_p)\)
in total variation on restoring \(p\). The matrix of second derivatives
at zero changes by the same amount because the logarithms move by
\(O(\delta_p)\). The sum of the restored quadratic terms thus has size
\(O_H(\delta)\), with total error \(O_H(\eta)\).

For \textup{(ii)} let \(\rho=M^{(p)}/M^{(p)}(D)\) and \(w=W_{p,i}-1\).
The expression being expanded is
\[
 \frac{\iint\psi(v,t)(1+w(v))(1+w(t))\,\rho(dv)\rho(dt)}
      {(1+\int w\,d\rho)^2}.
\]
Its quadratic terms use \(w(v)w(t)\),
\(-2(w(v)+w(t))\int w\,d\rho\) and \(3(\int w\,d\rho)^2\)
inside the integral against \(\psi\). Restoring the factor changes
each probability weight by \(O(\delta_p)\) as above. Summation gives
\eqref{eq:comp2} with a bound uniform in \(\psi\).
\end{proof}

The sign in \eqref{eq:comp} is the concave sign of Kahane's
covariance comparison \cite{Kah}, see \cite[Theorem 2.1]{RV}.
For a Gaussian uniqueness theorem using covariance control away
from the diagonal see \cite[Theorem 1.1]{JS}. In another arithmetic
model Keraitis \cite[proof of Theorem 10.3, Step 1]{Ker} uses
third-order errors in a prime-by-prime replacement with matching
covariances. In the present setting the two covariances at one
prime can differ at leading order. Restoring the omitted factor
in \eqref{eq:deriv} allows cancellation across primes while
retaining the coupling between the products at the two heights.

\subsection{Prime sums}

For \(L=\log y\) put \(P_y(t)=\sum_{p\le y}p^{-1}\cos(t\log p)\).
We record the estimates we use. With \(1/0=+\infty\),
\begin{align}
 P_y(t)&=\log\min(L,1/|t|)+O_C(1)
                                  &&(|t|\le C),\label{eq:smallfreq}\\
 P_y(t)&\ge -O(\log\log(4+|t|))   &&(t\in\R),\label{eq:largefreq}\\
 \sup_{y\ge M,\ c\le |t|\le C}|P_y(t)-P_M(t)|&=o_{c,C}(1)
                                      &&(M\to\infty,\ c>0).
                                      \label{eq:osc}
\end{align}
In the first two bounds one may insert \(p^{a/\log y}\) in the sum
for any bounded real \(a\), at bounded additive cost. The last bound
holds for the tail with the same insertion, uniformly for bounded \(a\).
Indeed the prime number theorem with the classical remainder
\(O(x\exp(-c_0\sqrt{\log x}))\) replaces the tail after \(M\) by
\(\int_{\log M}^{\log y}\cos(tu)\,du/u\) at cost
\(O((1+|t|)\exp(-c_1\sqrt{\log M}))\) by partial summation.
This gives \eqref{eq:osc} by integration by parts. Splitting the
integral at \(1/|t|\) gives \eqref{eq:smallfreq}. For
\eqref{eq:largefreq} and \(|t|>1\), first pay the harmonic prime
sum up to \(\exp(C_1\log^2(4+|t|))\) for large \(C_1\).
The changes in the first two bounds cost
\(O_a(\sum_{p\le y}(\log p)/(pL))=O_a(1)\). For the last, partial
summation applies to the bounded monotone multiplier.

\subsection{The factors and their linear covariances}

Take the normalized squared factors of \(F_y\) and \(D_y\) at
\(\sigma+iv\) with \(|\sigma-1/2|\le C/\log y\). Use \(b=2/5\)
for sufficiently large \(y\). With \(Z_p=f(p)\) or \(z(p)\)
respectively, both have linear term \(2p^{-\sigma}\Re(Z_p p^{-iv})\).
For coordinates with possibly different cutoffs \(y_1,y_2\) and
abscissae \(\sigma_1,\sigma_2\), the complex model gives
\[
   2\sum_{p\le y_1\wedge y_2}
                  \frac{\cos((v-w)\log p)}{p^{\sigma_1+\sigma_2}} .
\]
The real model has the additional term
\begin{equation}\label{eq:extra}
   2\sum_{p\le y_1\wedge y_2}
                  \frac{\cos((v+w)\log p)}{p^{\sigma_1+\sigma_2}} .
\end{equation}
Indeed \(2\cos v\cos w=\cos(v-w)+\cos(v+w)\).
On the primes common to the two products,
\(|\sigma_1+\sigma_2-1|\ll 1/\log(y_1\wedge y_2)\).

\section{The critical measure for real signs}\label{sec:measure}

Write \(m_{y,u}\) for the complex version of \eqref{eq:measure}.
Its law at each cutoff is invariant under translations of \(v\),
by rotating the independent phases. For either model write
\(P_{y,u}(v)\) for the density divided by \(B_y^2\), using a
superscript \(\rk\) or \(\spn\) to distinguish the two when needed.

\subsection{Two estimates on spectral mass}

We use the following part of Harper's Steinhaus upper bound.
For fixed \(0<q<1\),
\begin{equation}\label{eq:harper}
          \EE\, m_{y,0}([-1/2,1/2])^q\ll_q1 .
\end{equation}
For a direct statement see \cite[Theorem 1.7, (1.13)]{GW},
attributed there to Harper and Saksman--Webb. The weight
\(|1/2+iv|^{-2}\) in that estimate is bounded below on this
interval. Equivalently, in \cite[\S4.1, proof of the upper bound
in Theorem 1 from Key Propositions 1 and 2]{Har} take \(k=0\)
and \(x=y^e\). The prime cutoff is then \(y\), the real part is
\(1/2\), and the bound on the integral in \(L^q\) is
\(O_q(\log y/\sqrt{\log\log y})\) for \(2/3\le q<1\) fixed.
Here \(\EE|D_y(1/2+iv)|^2=\prod_{p\le y}(1-1/p)^{-1}
\asymp\log y\). Smaller orders follow by concavity.
See also the extraction of this estimate in
\cite[proof of Lemma 2.6]{Ver}.

\begin{lem}\label{lem:mass}
Uniformly for \(|u|\le U\) with \(U\) fixed, \(0<q<1\) fixed
and \(I_n=[n-1/2,n+1/2]\), \(n\in\Z\),
\begin{equation}\label{eq:unit}
 \EE \nu_{y,u}(I_n)^q +\EE m_{y,u}(I_n)^q
      \ll_{q,U} (\log(4+|n|))^{C_{q,U}} .
\end{equation}
For \(1/\log y\le d\le1\),
\begin{equation}\label{eq:origin}
 \EE \nu_{y,u}([-d,d])^q
   \ll_{q,U} d^{3q-2q^2}
       \left(\frac{\log\log y}{1+\log(d\log y)}\right)^{q/2}.
\end{equation}
All assertions involving bounded shifts apply for sufficiently
large \(y\) in terms of \(U\).
\end{lem}
\begin{proof}
Compare with \(m_{y,0}\) on \(I_n\). The covariance difference
from the shift is bounded by the observation following
\eqref{eq:osc}. In the real case the extra sum in \eqref{eq:extra}
is bounded below by \(-O_U(\log\log(4+|n|))\). Now
\eqref{eq:comp} and translation invariance give \eqref{eq:unit}.

For \eqref{eq:origin} put \(v=da,\ w=db\) with \(|a|,|b|\le1\).
Compare the mean-one real product at \(da\) with the mean-one
Steinhaus product at \(a\), cutoff \(y^d\), shift zero. Their
linear covariance difference is
\[
 2P_y(d(a-b))-2P_{y^d}(a-b)+2P_y(d(a+b))+O_U(1)
                  \ \ge\ 4\log(1/d)-O_U(1).
\]
Indeed the two minima in the difference of the first two logarithms
are in the ratio \(1/d\), including at \(a=b\).
The last minimum is at least \(1/(2d)\).
By \eqref{eq:comp} this gives \(d^{2q(1-q)}\) in the upper bound.
The change of variable gives \(d^q\), and \eqref{eq:harper}
at height \(y^d\) gives the ratio of logarithms. For bounded
\(d\log y\) use the mean-one bound in place of \eqref{eq:harper}.
\end{proof}

For later use put \(\delta_y=1/\log y\). For \(0<q<1/2\),
\begin{equation}\label{eq:pole}
 \limsup_{y\to\infty}
 \EE\left(\int_{|v|\le d}
           \frac{\nu_{y,u}(dv)}{v^2+\delta_y^2}\right)^q
        \ll_{q,U} d^{q(1-2q)},\qquad 0<d\le1.
\end{equation}
The full integral up to \(d=1\) also has bounded \(q\)-moment
uniformly for large \(y\). To see this sum \eqref{eq:origin} on
dyadic annuli down to radius \(\delta_y\), using subadditivity
of the \(q\)-th power. The innermost interval of radius between
\(\delta_y\) and \(2\delta_y\) costs its mass divided by \(\delta_y^2\).
Above radius \(\sqrt{\delta_y}\) the ratio of logarithms is bounded.
Below it the geometric decay of the factor with exponent
\(q(1-2q)>0\) absorbs \((\log\log y)^{q/2}\).
This is the step where one must keep both cosines near zero.

\subsection{Transferring convergence in probability}

We use \cite[Theorem 1.1]{GW} in the following form. On any compact
interval the measures \(m_{y,u}\) converge weakly in probability for
fixed \(u\ge0\), to the same nontrivial atomless random Radon
measure \(m\). It has full support almost surely. Indeed, the
law is translation invariant. For a fixed continuous nonnegative test
positive on an open interval, vanishing of the limiting integral
is a tail event. To see this, divide the approximating measures
by the product of the first finitely many normalized factors.
The factors converge uniformly on the compact to strictly positive
continuous functions. The new limit is measurable with respect
to the remaining primes and has the same null sets. The zero-one
law and countably many translates covering the line exclude
vanishing almost surely. Apply this argument to a countable base
of intervals.

Fix a compact interval \(I\subset(0,\infty)\) and a nonnegative
continuous test \(h\) on \(I\) with positive integral.
Choose a cutoff \(M\), and in \(\nu_{y,u}\) replace the factors
at \(p>M\) by those of \(m_{y,u}\), using independent phases.
For fixed \(M\) these mixed measures converge in probability
on the enlarged space, to
\begin{equation}\label{eq:hybrid}
                  \frac{P^\rk_{M,0}(v)}{P^\spn_{M,0}(v)}\,m(dv).
\end{equation}
This holds jointly at any two fixed shifts \(u_1,u_2\ge0\)
as \(y_1,y_2\to\infty\), since the ratio for finitely many
primes converges locally uniformly. The limiting integral of
\(h\) is finite and strictly positive.

Apply \eqref{eq:comp2}(i) on two copies of \(I\) with starting
measures \(B_{y_i}^2\) times Lebesgue measure. One may condition
on the factors at \(p\le M\) and put them into the starting
measures. Use the bounded smooth function
\[
           1-\exp\{-(\log A_1-\log A_2)^2\}
\]
of the two masses against \(h\). On all four pairs of copies
the covariance difference after \(M\) is \(o_M(1)\),
uniformly in \(y_1,y_2\ge M\), by \eqref{eq:extra}
and \eqref{eq:osc}. The cubic error after \(M\) tends to zero
as well. The expectation of the test for the mixed products
tends to zero at fixed \(M\) by \eqref{eq:hybrid}. Taking upper
limits and then \(M\to\infty\) proves the Cauchy criterion in
probability for the logarithms of the original masses. They have
a finite limit, common to the two shifts.

For \(u=0\) take a countable dense family of continuous tests
on \(I\), including one, using differences of nonnegative tests.
Every sequence of cutoffs tending to infinity has a subsequence
along which all these integrals converge almost surely, and
the total masses stay bounded. Positivity and uniform approximation
then give a unique limit measure on \(I\). It is measurable and
the convergence is in probability, since the limiting integrals
on the dense family were already fixed. The same argument for
each \(u\ge0\) gives the same measure. Countably many tests on
a base show full support on \(I\).

To see diffuseness, use \eqref{eq:comp2}(ii) with
\(\psi(v,w)=(1-j|v-w|)_+\). At fixed \(M,j\) both functionals
pass to their limits in expectation, by weak convergence and
positivity of the masses. Next let \(j\to\infty\).
For \eqref{eq:hybrid} the answer is zero by diffuseness.
The error bound for the real measure is independent of \(j\)
and tends to zero with \(M\). The sum of the squares of its
normalized atomic masses therefore vanishes almost surely.

On nested compact intervals the restrictions agree, since the
endpoints have zero mass. This constructs \(\nu\) on the positive
half-line. Reflect and set its mass at zero to zero. Estimate
\eqref{eq:pole} passes first to closed annuli and then by monotone
convergence to the punctured interval, with \(v^{-2}\) in place of
the regularized weight. It also makes the approximating masses near
zero negligible in probability, proving the claimed vague
convergence on \(\R\). Estimate \eqref{eq:unit} passes to \(\nu\).
Summing it with any fixed \(q>1/2\) less than one gives
the tail assertion of Theorem~\ref{th:nu}.

\subsection{Why the limit has infinite mean}

Suppose \(\EE\nu(I)<\infty\) on a nondegenerate compact interval
in the positive half-line. Put \(\lambda(H)=\EE\nu(H)\)
for Borel \(H\subset I\). Write \(\Flt_y\) for the signs at
\(p\le y\). For each \(y\),
\(\nu/P^\rk_{y,0}\) depends only on the remaining primes, by
the same removal argument as above. Hence
\[
       \EE[\nu(I)\mid\Flt_y]=\int_I P^\rk_{y,0}(v)\,\lambda(dv).
\]
Here the expectation of the divided measure equals \(\lambda\)
by independence and the pointwise mean one of the removed density.
For \(0<q<1\), \eqref{eq:comp} and \eqref{eq:smallfreq} bound
the \(q\)-moment on the right by a constant times the corresponding
moment for \(P^\spn_{y,0}\). That moment tends to zero even for
this arbitrary finite \(\lambda\). By stationarity and concavity it
is at most
\[
 \EE\left(\int_0^1\int_I P^\spn_{y,0}(v+t)\,\lambda(dv)\dt\right)^q
 \le \lambda(I)^q
       \EE\left(\int_{I+[0,1]}P^\spn_{y,0}(t)\dt\right)^q
          \ll_{I,q}\lambda(I)^q B_y^{-2q}
\]
by \eqref{eq:harper}. Martingale convergence would now give
\(\nu(I)=0\) almost surely. This contradicts full support and
finishes the proof of Theorem~\ref{th:nu} for \(u\ge0\).

\subsection{Two nearby frequencies and the derivative of the product}
\label{sec:nearby}

The factor determining the limiting conditional variance can already
be seen by comparing nearby frequencies in the critical measure.
For either \(\Pi_y=F_y\) or \(\Pi_y=D_y\) write \(\mu_\infty=\nu\)
or \(m\), respectively, and put \(L_y=\log y\). Set
\[
           M(z)=\exp\left(\int_0^1\frac{e^{-zx}-1}x\,dx\right).
\]
For \(h\) continuous with compact support on \(\R\) define
\[
 \mathcal H_y(z,w)=\frac{B_y^2}{\EE|\Pi_y(1/2)|^2}
       \int_\R h(v)\Pi_y(s_v+z/L_y)
           \overline{\Pi_y(s_v+\overline w/L_y)}\,dv .
\]

\begin{prop}\label{pr:nearby}
Locally uniformly on \(\C^2\), in probability,
\[
                 \mathcal H_y(z,w)\longrightarrow
                               M(z+w)\mu_\infty(h).
\]
The same conclusion holds after any fixed mixed derivative on
both sides.
\end{prop}
\begin{proof}
For large enough \(y\) the functions are holomorphic on any
given polydisc. At \(z=u/2+ia,\ w=u/2-ia\) for \(u>0\),
\(a\in\R\), the integrand uses a squared modulus translated by
\(a/L_y\). Translating \(h\) by this vanishing amount costs
\(o_{\PP}(1)\) after normalization by \eqref{eq:unit}.
The mean square at \(\sigma_y(u)\) divided by that at \(1/2\)
tends to \(M(u)\). Indeed the logarithm of the ratio is
\(\sum_{p\le y}(p^{-u/L_y}-1)/p+o(1)\), by summable
bounds on the higher powers, and partial summation gives the
logarithm of \(M(u)\). Now the positive-shift case of Theorem~\ref{th:nu} and
\cite[Theorem 1.1]{GW} give the required convergence at these
points for the respective models.

For each fixed \(0<q<1\), on any fixed polydisc we have
\(\sup_{z,w}\EE|\mathcal H_y(z,w)|^q\ll1\). This follows by
Cauchy--Schwarz first in \(v\) and then in expectation,
using \eqref{eq:unit} for the two real parts of the shifts.
The ratios of mean squares are bounded uniformly for bounded
shifts of either sign by the same prime sum estimate.
The submean inequality for the \(q\)-th power of the modulus
in each variable gives
\[
            \EE\sup_{|z|,|w|\le R}|\mathcal H_y(z,w)|^q
                      \ll_{R,h,q}1,
\]
by integrating on the polydisc of radius \(R+1\).

For completeness the values obtained above determine the whole
limit. Make the complex linear change of variables
\((z,w)=(u/2+ia,u/2-ia)\). On a small real rectangle with \(u>0\)
in these variables, a dense countable set is a uniqueness set
by continuity and the one-variable identity theorem twice.
On a polydisc centred at zero large enough to contain that rectangle
and a prescribed compact set, the differences from the proposed
limit are bounded with arbitrarily high probability, by a sufficiently
large constant. Within such a bound, smallness on finitely many
points of the uniqueness set forces any prescribed smallness on
the compact in the interior. Otherwise a sequence tending to zero
on the countable set would have a locally uniformly converging
subsequence, by Cauchy's estimates and compactness, with a nonzero
limit somewhere on the compact. This proves uniform convergence
in probability there. Cauchy's formula gives all derivatives.
\end{proof}

In particular, at \(z=w=u/2\), the mean-square ratio tends to
\(M(u)>0\) also for fixed \(u<0\), by the same prime sum.
Division by this ratio proves the negative-shift assertion for
the normalized measures and completes Theorem~\ref{th:nu}. Taking \(z=ib,\ w=0\) gives the limiting correlation
at a separation \(b/L_y\). Differentiating once in each variable
at zero gives
\[
       \frac{B_y^2}{L_y^2\,\EE|\Pi_y(1/2)|^2}
           \int_\R h(v)|\Pi'_y(s_v)|^2\,dv
                     \ \toP\ \tfrac32\mu_\infty(h),
\]
since \(M''(0)=1+1/2\). The normalization here is that of the
original product, before differentiating.

\section{The square-root term and the Mellin line}\label{sec:weights}

We write all sign sums using \(g\). The three basic weights, with
\(z>0\), are
\[
  W_R(z)=\one_{z\ge1},\qquad W_E(z)=\lfloor\sqrt z\rfloor,\qquad
  W_A(z)=\sqrt z\,\one_{z\ge1}.
\]
Let \(W\) be any fixed real linear combination of their dilates
\(W_i(tz)\) with fixed \(t>0\). Write \(c(W)\) for the coefficient
of \(\sqrt z\) at infinity, so that \(W(z)=c(W)\sqrt z+O_W(1)\)
there. Use two weights and one meromorphic transform,
\[
 W^+=W,\qquad W^-(z)=W(z)-c(W)\sqrt z,\qquad
 \wh W(s)=\int_0^\infty W(z)z^{-s}\frac{dz}{z}
                    \quad(\Re s>1/2).
\]
On \(0<\Re s<1/2\) the continuation is the same integral with
\(W^-\) instead. Indeed splitting at one gives a term
\(c(W)/(s-1/2)\) from opposite ends with the same sign.
The transforms before dilation are
\begin{equation}\label{eq:mellin}
        \frac1s,\qquad \frac{\zeta(2s)}s,\qquad
        \frac1{s-1/2}.
\end{equation}
For the middle identity sum the indicators \(z\ge k^2\).
A dilation by \(t\) multiplies the transform by \(t^s\).
The third coordinate at time \(t\) uses \(t^{-1/2}W_A(tz)\),
giving exactly \eqref{eq:kernels}.

\subsection{Spectral integrals on either side}

Let \(\prm(d)\) denote the largest prime divisor
of \(d>1\), with \(\prm(1)=1\). Write
\[
 T_y^\pm(W,z)=\sum_{\prm(d)\le y}g(d)W^\pm(z/d),\qquad
 I_y^\pm(W,u)=\frac{B_y^2}{\log y}
    \int_0^\infty |T_y^\pm(W,z)|^2\,\frac{dz}{z^{1+2\sigma_y(u)}} .
\]
Use \(+\) for fixed \(u>0\), and \(-\) for fixed \(u<0\).
The sum is finite on squarefree integers. Mellin Plancherel,
or Fourier Plancherel in \(\log z\), gives
\begin{equation}\label{eq:parseval}
 I_y^\pm(W,u)=
   \frac{\EE|F_y(\sigma_y(u))|^2}{2\pi\log y}
   \int_\R|\wh W(\sigma_y(u)+iv)|^2\,\nu_{y,u}(dv).
\end{equation}
In the complex case we only use \(W_R\) and its dilates.
There \(g\) is replaced by \(z(n)\), written with its argument
to distinguish the phase from the real variable \(z\).
The product \(D_y\) and measure \(m_{y,u}\) occur on the right.
The Euler series for finitely many primes is absolutely convergent
in \(\Re s>0\), so the identity follows by summing in the weighted
\(L^2\) norm.

The factor before \(1/(2\pi)\) in \eqref{eq:parseval} tends,
for each fixed real \(u\), to
\begin{equation}\label{eq:meanproduct}
                 c_*\exp\left(\gamma_{\rm E}+
                        \int_0^1\frac{e^{-uw}-1}{w}\,dw\right),
\end{equation}
with \(c_*\) replaced by one for the complex model. At \(u=0\)
this is Mertens' product theorem. Subtracting logarithms at the
two abscissae leaves
\(\sum_{p\le y}(p^{-u/\log y}-1)/p+o(1)\), since the
higher powers are dominated by a summable series and their
differences tend to zero. Partial summation gives the integral.

\begin{lem}\label{lem:integrals}
For fixed \(u\ne0\) and \(0<q<1/2\),
\(\EE I_y^\pm(W,u)^q\ll_{W,u,q}1\).
For either sign, \(I_y^\pm(W,u)\) converges in probability to
\[
  \exp\left(\gamma_{\rm E}+\int_0^1\frac{e^{-uw}-1}{w}\,dw\right)
                 \QF(K,K),\qquad K(v)=\wh W(s_v).
\]
Here the convergence refers to the real model.
\end{lem}
\begin{proof}
On \(|v|\le1\) the squared transform is
\(O_{W,u}((v^2+\delta_y^2)^{-1})\), so use \eqref{eq:pole}.
Away from zero we have, for each fixed \(\eta>0\) and
sufficiently large \(y\),
\begin{equation}\label{eq:transform}
       |\wh W(\sigma_y(u)+iv)|\ll_{W,\eta,u}
                   (1+|v|)^{-1+\eta}\qquad(|v|\ge1).
\end{equation}
For the zeta term use Euler summation up to \((2+|v|)^2\),
with error \(O((1+|v|)(2+|v|)^{-4\sigma_y(u)})\). The sum and
integral term cost \(O_\eta((1+|v|)^\eta)\) as soon as
\(2\sigma_y(u)\) is sufficiently close to one. Estimate
\eqref{eq:unit} and subadditivity at an order \(q'\) strictly
between \(1/2\) and one, with \(2q'(1-\eta)>1\), now give a
uniformly vanishing tail in \(L^{q'}\). This proves the moment
bound and allows the restriction to compact annuli for convergence.
There the transforms converge uniformly. Use
Proposition~\ref{pr:nearby} with \(z=w=u/2\),
\eqref{eq:meanproduct} and the absence of atoms.
\end{proof}

\subsection{Increments at a fixed ratio}

For \(0<h\le\log 2\) take any weight \(U_h\) in the following list,
with the first one also used for the complex model,
\begin{align}
 &W_R(e^h z)-W_R(z),\qquad
   W_E(e^h z)-e^{h/2}W_E(z),\notag\\
 &e^{-h/2}W_A(e^h z)-W_A(z).\label{eq:increments}
\end{align}
Their square-root coefficients vanish. In the last case
\(X^{-1/2}\sum_d g(d)U_h(x/d)\) equals
\(\sqrt{x/X}(A(e^h x)-A(x))\).
The three transforms are those of \eqref{eq:mellin} times
\[
 e^{hs}-1,\qquad e^{hs}-e^{h/2},\qquad e^{h(s-1/2)}-1
\]
respectively. The last two factors vanish at the pole.
For fixed \(u\ne0\) they give
\begin{equation}\label{eq:htrans}
 |\wh U_h(\sigma_y(u)+iv)|\ll_{\eta,u}
       (1+|v|)^\eta\min(h,(1+|v|)^{-1}).
\end{equation}
By \eqref{eq:parseval}, \eqref{eq:unit} and summation over \(I_n\),
for \(1/2<q<1\) and \(0<\eta<2q-1\) we obtain
\begin{equation}\label{eq:hgain}
             \EE I_y^-(U_h,-1)^q\ll_{q,\eta} h^{2q-1-\eta}.
\end{equation}
Indeed use a smaller \(\eta\) in \eqref{eq:htrans}, absorb the
logarithms, and sum \(h^{2q}\) up to \(1/h\) and
\(|n|^{-2q}\) beyond, with the indicated small power losses.
For \(q=1\) the same bound follows directly from the mean density
if we replace \(I_y^-\) by \(I_y^-/B_y^2\).
For any fixed \(W\) with \(c(W)=0\), the corresponding estimates
without the power of \(h\) hold by \eqref{eq:transform} and
boundedness near \(s=1/2\) after cancellation of the pole.
These statements include the complex model for the weights
applicable there.

\section{A maximal estimate for one range of primes}\label{sec:prime}

Two features of the estimate are useful. The cost of the maximum
over times is logarithmic when all increments have the same ratio
of endpoints. Also the contribution of the primes below \(X^\epsilon\)
can be summed without changing the critical normalization.
We give details for both uses.

\subsection{Taking a maximum before expectation}

In the following inequality \(\xi_p\) are the independent signs or
phases, \(\Flt_{p-}\) is generated by the variables at primes below
\(p\), and the coefficients \(a_{j,p}\) are \(\Flt_{p-}\)-measurable.
Use a finite range of primes and \(1\le j\le D\).
Write
\[
 M_*=\max_{j,v}\left|\sum_{p\le v}a_{j,p}\xi_p\right|,
       \qquad V_*=\max_j\sum_p|a_{j,p}|^2 .
\]
For \(0<r\le2\) one has
\begin{equation}\label{eq:goodlambda}
         \|M_*\|_r\ll_r\sqrt{\log(2D)}\,\|\sqrt{V_*}\|_r .
\end{equation}
We use \(\|U\|_r=(\EE|U|^r)^{1/r}\) also when \(r<1\).

Indeed the conditional exponential moment of the real part of an
increment is bounded by \(\exp(t^2|a_{j,p}|^2/2)\) at argument
\(t\in\R\), by symmetry and \(\cosh u\le\exp(u^2/2)\).
The exponential supermartingale, stopped at a first passage, gives
the bound \(4\exp(-u^2/(4v))\) for the probability of reaching
modulus \(u\) with accumulated squared coefficients at most \(v\).
Use both signs of both parts, each with threshold \(u/\sqrt2\).
The estimate is valid conditionally after any stopping time.
Stop when the first of the \(D\) processes exceeds \(\lambda>0\).
On \(V_*\le b^2\lambda^2\) the overshoot of any process at this
step is at most \(b\lambda\). Thus for \(0<b\le1/2\),
\[
 \PP(M_*>2\lambda)\le\PP(V_*>b^2\lambda^2)
       +4D e^{-1/(16b^2)}\PP(M_*>\lambda).
\]
Choose \(b=c/\sqrt{\log(2D)}\) with \(c\) small and integrate
against \(r\lambda^{r-1}\). This proves \eqref{eq:goodlambda}.
All uses below have bounded coefficients for fixed \(X\).

\subsection{Smoothing the largest prime}

Put \(L=\log X\), \(\ell=\log\log X\), \(\Delta=L^{-K}\) for a
large fixed \(K\). To unify notation let \(a(n)=g(n)\)
in the real model and \(a(n)=z(n)\) in the complex model.
For \(X\le x\le 2X\) consider the coefficient
\[
  C_p(x)=\sum_{\prm(d)<p} a(d)H(x/(pd))
\]
or the same sum with further deterministic restrictions on \(d\).
Here \(H=W^\pm\) or \(H=U_h\), with the model restrictions above.
Write \(C_p(x;t)\) for the result of replacing \(p\) by \(t\)
only inside \(H\).
For \(p\le C X\), summed over any subrange, we have
\begin{equation}\label{eq:smooth}
 \sum_p\sup_{p\le t\le p(1+\Delta)}
       \sum_{\substack{\prm(d)<p\\\text{allowed }d}}
       |a(d)|^2\,|H(x/(pd))-H(x/(td))|^2
       \ll_W X\Delta+1+X\Delta^2 L .
\end{equation}
The left side is deterministic. Its use is to bound
\(\sum_p\EE|C_p(x)-C_p(x;t_p)|^2\) for any deterministic choices
of \(t_p\), by orthogonality. We do not interchange an expectation
with a supremum of random sums.

To verify \eqref{eq:smooth}, consider one dilate of a basic weight
with argument \(b x/(pd)\). Here \(b\) is bounded above and away
from zero, including for \eqref{eq:increments}. The indicator
can jump only for \(n=pd\) in an interval of length \(O(X\Delta)\),
and \(p\) is determined by \(n\). The smooth part of a square-root
weight varies by \(O(\Delta\sqrt{X/n})\). For the floor, the change
is bounded by this same quantity plus the indicator that at least
one integer is crossed. In that case \(nk^2\) lies in the same
short interval for some \(k\ge1\). Here \(n\) is squarefree,
so these pairs are counted by the integers in the interval.
Finally \(\sum 1/n\ll L\) over all eligible \(n\), even without a
size restriction when \(\prm(n)\le C X\), by Mertens' product
bound. Squaring and summing proves \eqref{eq:smooth}.

\subsection{A common integral for all times}

Let \(2\le u\le 4\ell^2\), \(Y=X^{1/(2u)}\) and take a subinterval
of \(Y<p\le Y^2\). Use \(H=W^-\) or \(U_h\). In this subsection
\(C_p\) has no further restrictions. For a set \(\mathcal X\)
of \(D\) values in \([X,2X]\), use \(V_*\) with \(j\) indexing
\(\mathcal X\) and coefficients \(C_p(x)\).
Let \(T_v(H,\xi)=\sum_{\prm(d)\le v} a(d)H(\xi/d)\).
For some nonnegative \(\mathcal R_0\),
\begin{align}
 V_*&\ll \mathcal R_0+
   \frac{X}{\log Y}\int_{X/(2Y^2)}^\infty
      \sup_{Y\le v\le Y^2}|T_v(H,\xi)|^2\,\frac{d\xi}{\xi^2},
                                             \label{eq:common}\\
 \EE\mathcal R_0&\ll_W D(X\Delta+1+X\Delta^2 L).
                                             \label{eq:smoothcost}
\end{align}
Indeed average over \(p\le t\le p(1+\Delta)\) with density
\(1/(p\Delta)\), using \(|a+b|^2\le2|a|^2+2|b|^2\).
The squared differences summed over times give \(\mathcal R_0\)
by \eqref{eq:smooth}. At a given \(t\) the total density of
primes is at most \(C/\log Y\). This follows from the prime
number theorem with remainder as above, since
\(\log Y\ge L/(8\ell^2)\), so the remainder beats every fixed power
of \(L^{-1}\). The cutoff at \(p-\) is covered by the supremum.
Changing variables to \(\xi=x/t\) in the remaining integral gives
\eqref{eq:common}. All dependence on the time \(x\) has now gone.

Put \(\sigma=\sigma_Y(-1)\).
For each \(\xi\), \(T_v(H,\xi)\) is a martingale in the cutoff \(v\).
In the complex case the terms added at \(p\) can have powers of
\(z(p)\), all of positive degree. Conditional Doob in \(L^2\)
followed by orthogonality gives
\begin{align*}
 \EE\left[\sup_{Y\le v\le Y^2}|T_v(H,\xi)|^2\mid\Flt_Y\right]
    &\le4\EE[|T_{Y^2}(H,\xi)|^2\mid\Flt_Y]\\
    &\le4\sum_{b}|T_Y(H,\xi/b)|^2 .
\end{align*}
Here \(b=1\) or all its prime factors are in \((Y,Y^2]\).
The sum may include all powers, since inadmissible squares in
the real model have zero weight. In the integral of
\eqref{eq:common} we can replace \(\xi^{-2}\) by
\[
      (X/(2Y^2))^{2\sigma-1}\xi^{-1-2\sigma}
                      \ll e^{-2u}\xi^{-1-2\sigma}.
\]
Enlarge the domain to \((0,\infty)\) and change variables to
\(\xi/b\). The cost is
\(\sum_b b^{-2\sigma}=\prod_{Y<p\le Y^2}
 (1-p^{-2\sigma})^{-1}\ll1\), by Mertens. Thus the conditional
expectation of the integral term in \eqref{eq:common}, including
its prefactor, is
\begin{equation}\label{eq:mainv}
         \ll X e^{-2u} B_Y^{-2} I_Y^-(W,-1),
\end{equation}
where \(W=U_h\) in the increment case. We will also use this
calculation for \(1/2\le u\le 2\). The same proof applies with
an absolute multiplicative constant, even if the upper prime
cutoff \(Y^2\) exceeds \(X\).

\begin{prop}\label{prop:range}
Let \(1/2\le u\le4\ell^2\), \(D\le L^{K_0}\) with \(K_0\) fixed.
For any fixed \(J>0\)
choose \(K\) sufficiently large in terms of \(J,K_0\).
On any subinterval \(\mathcal P\) of the prime range above with
\(p\le C X\), put
\[
  U_*=\max_{x\in\mathcal X}
               \left|\sum_{p\in\mathcal P}\xi_p C_p(x)\right|.
\]
For \(W^-\) and \(0<q<1/2\),
\[
 \left\|\frac{B_X U_*}{\sqrt X}\right\|_{2q}
    \ll_{W,q} \sqrt{\log(2D)}\,(e^{-u}+L^{-J}).
\]
For \(U_h\), \(1/2<q<1\) and fixed \(0<\eta<1-1/(2q)\),
\begin{equation}\label{eq:range}
 \left\|\frac{B_X U_*}{\sqrt X}\right\|_{2q}
  \ll_{q,\eta} \sqrt{\log(2D)}
           \left(e^{-u}h^{1-1/(2q)-\eta}+L^{-J}\right).
\end{equation}
The latter also holds for \(q=1\), \(0<\eta<1/2\), upon omitting
the factor \(B_X\).
For any fixed \(W\) with \(c(W)=0\) it holds with the power of
\(h\) replaced by one and an implied constant depending also on \(W\).
\end{prop}
\begin{proof}
In the notation \(C_p(x)\) we take the weight specified in the
statement. Apply \eqref{eq:goodlambda} with \(r=2q\). In the
\(q\)-moment of the right side of \eqref{eq:common} use subadditivity
and conditional Jensen's inequality for \eqref{eq:mainv}.
Now \(B_X/B_Y\ll1\). Apply Lemma~\ref{lem:integrals} or
\eqref{eq:hgain} with power loss at most \(2q\eta\), as appropriate.
The unscaled case follows by the last observation of
Section~\ref{sec:weights}. The error \eqref{eq:smoothcost} gives
the stated bound by the choice of \(K\).
\end{proof}

\section{Separating the two largest primes}\label{sec:bands}

For a fixed weight \(W\) in the real model let
\[
           S_X(W)=\frac{B_X}{\sqrt X}\sum_d g(d)W(X/d).
\]
Choose \(A_0\ge2\) so that \(W(z)=0\) for \(z<1/A_0\). Fix
\(0<\epsilon<1/4\). Partition \([\epsilon,2]\) into consecutive
intervals \([a,b]\) of length at most \(\delta\), with a finite
partition independent of \(X\). We write \(\sum_{[a,b]}\) for
summation over these intervals. As in \cite[(4.3)]{GW} we retain
\begin{equation}\label{eq:truncate}
 S_X^{\epsilon,\delta}(W)=
    \frac{B_X}{\sqrt X}
    \sum_{[a,b]}\ \sum_{X^a<p\le X^b}
                        f(p)T_{X^a}^+(W,X/p).
\end{equation}
Only \(p\le A_0 X\) contribute. Each summand is a martingale
difference in \(p\). We must control the terms with all prime
factors at most \(X^\epsilon\) and those with the two largest in
one band. The two estimates use opposite signs of the Mellin shift.

\subsection{The initial primes}

For \(0<q<1/2\),
\begin{equation}\label{eq:initial}
 \limsup_{X\to\infty}
     \left\|\frac{B_X}{\sqrt X}T_{X^\epsilon}^+(W,X)\right\|_{2q}
                       \ll_{W,q}e^{-c/\epsilon}.
\end{equation}
First the difference with \(T_{X^\epsilon}^-\) is
\(c(W)\sqrt X F_{X^\epsilon}(1/2)\). For \(0<r<1\), expanding
each factor and using Mertens gives
\[
  \EE F_y(1/2)^r
       =\prod_{p\le y}(1+r(r-1)/(2p)+O_r(p^{-2}))
              \ll_r (\log y)^{-r(1-r)/2}.
\]
It follows that the normalized difference tends to zero in
\(L^{2q}\) for fixed \(\epsilon\).

Split the primes up to \(X^\epsilon\) into ranges
\(X^{1/(2u)}<p\le X^{1/u}\), starting with \(u=1/\epsilon\)
and doubling until the remaining cutoff \(Y_0=X^{1/u_0}\)
has \(\ell^2\le u_0\le 2\ell^2\), for large \(X\).
Apply Proposition~\ref{prop:range} to the largest prime of each
squarefree \(d\) above this cutoff, with \(H=W^-\) and \(D=1\).
Summing the \(2q\)-powers gives the claimed exponential bound.
The accumulated \(O((1+\log \ell)L^{-2qJ})\) vanishes.

For clarity, the small cutoff satisfies
\begin{equation}\label{eq:ultra}
 \#\{d\le C X:\prm(d)\le Y_0\}
        +X\sum_{\substack{d>X\\\prm(d)\le Y_0}}\frac1d
          \ll_C X e^{-u_0}\log Y_0 .
\end{equation}
Use the Euler product of exponent \(1-1/\log Y_0\), bounded by
\(O(\log Y_0)\) by the same prime sum as in \eqref{eq:meanproduct}.
For the count multiply this product by
\((CX)^{1-1/\log Y_0}\), and for the reciprocal sum use
\(X^{-1/\log Y_0}\). Since
\(|W^-(z)|\ll_W\min(1,\sqrt z)\), ordinary orthogonality shows
that the remaining normalized term tends to zero in \(L^2\).
This proves \eqref{eq:initial}.

\subsection{Two primes in the same band}

Let \(y=X^\epsilon\). For \(X^a<p\le X^b\) set
\[
 D_p=\sum_{X^a<\prm(d)<p}g(d)W(X/(pd)),\qquad
 V=\frac{B_X^2}{X}\sum_{p>y}|D_p|^2
\]
where the sum uses the bands in \eqref{eq:truncate}. We show,
for every \(0<q<1/2\), that
\begin{equation}\label{eq:two}
                    \limsup_{X\to\infty}\EE V^q
                                  \ll_{W,\epsilon,q}\delta^q .
\end{equation}
By \eqref{eq:goodlambda} with \(D=1\) this suffices for the
martingale sum of the discarded terms.

Use \eqref{eq:smooth} and the density estimate leading to
\eqref{eq:common}, now retaining each integration interval.
Take \(K=10\) for example. For a nonnegative remainder \(R_0\)
with \(\EE R_0=o(1)\),
\begin{equation}\label{eq:bandint}
 V\ll_\epsilon R_0+\frac{B_X^2}{L}
    \sum_{[a,b]}\int_{X^a}^{(1+\Delta)X^b}
       \sup_{X^a\le v\le X^b}
        |T_v^+(W,X/t)-T_{X^a}^+(W,X/t)|^2\,\frac{dt}{X}.
\end{equation}
Here the enlarged interval is harmless even when \(X^b>A_0 X\).
Conditional on \(\Flt_y\), use Doob's inequality on the difference
martingale on each band. Orthogonality in the primes above \(y\)
bounds the resulting conditional expectation of the supremum by
\[
            4\sum_{q_1,d'} |T_y^+(W,X/(tq_1d'))|^2 ,
\]
where \(q_1\) is prime in \((X^a,X^b]\) and the prime factors of
\(d'\) lie in \((y,q_1)\). Indeed write the part of \(d\) above
\(y\) as \(q_1d'\) with its largest prime singled out. Squarefree
restrictions on \(d'\) may be dropped after squaring.

Set \(\zeta_0=X/(tq_1d')\), so that
\(|dt|/X=d\zeta_0/(q_1d'\zeta_0^2)\) with the orientation reversed.
At fixed \(d'\) and \(\zeta_0\), the common band implies
\[
     \frac{X}{\zeta_0d'}\,\frac{X^{-\delta}}{1+\Delta}
           \le q_1^2\le \frac{X}{\zeta_0d'}\,X^\delta .
\]
Each prime belongs to just one band. Thus over \emph{all} bands
the relevant sum of \(1/q_1\) is \(O_\epsilon(\delta+1/L)\),
by the prime harmonic estimate on intervals above \(X^\epsilon\).
Extending the primes in \(d'\) to the whole range
\((X^\epsilon,X^2]\) costs \(\sum_{d'}1/d'\ll_\epsilon1\).
This use of the common band avoids multiplying the small factor
by the number of bands.

The integration argument \(\zeta_0\) is at most \(X\).
For \(\sigma=\sigma_y(1)\) we have
\(\zeta_0^{-2}\le e^{1/\epsilon}\zeta_0^{-1-2\sigma}\) there.
Consequently the conditional expectation of the integral term
in \eqref{eq:bandint}, including its prefactor, is
\[
                    \ll_\epsilon(\delta+1/L) I_y^+(W,1).
\]
Conditional Jensen's inequality and Lemma~\ref{lem:integrals}
give \eqref{eq:two}. Combining \eqref{eq:initial} and
\eqref{eq:two}, we obtain
\begin{equation}\label{eq:truncerror}
 \lim_{\epsilon\downarrow0}\limsup_{\delta\downarrow0}
 \limsup_{X\to\infty}\EE |S_X(W)-S_X^{\epsilon,\delta}(W)|^{2q}=0
             \qquad(0<q<1/2).
\end{equation}
No first moment convergence of the two discarded sums was needed.

\section{The limiting conditional variance}\label{sec:bracket}

\subsection{Energy on the logarithmic scale}

Define the Dickman function \(\rho\) by \(\rho(w)=0\) for \(w<0\),
\(\rho(w)=1\) on \([0,1]\), and
\(w\rho'(w)=-\rho(w-1)\) for \(w>1\), with continuity on
\([0,\infty)\). We use
\begin{equation}\label{eq:dick}
 \int_0^\infty e^{-uw}\rho(w)\,dw
     =\exp\left(\gamma_{\rm E}+\int_0^1\frac{e^{-uv}-1}v\,dv\right),
 \qquad
 \int_0^\infty\frac{\rho(w)}{w+1}\,dw=1 .
\end{equation}
Indeed \(w\rho(w)=\int_{w-1}^w\rho(t)\dt\) implies positivity
and, with monotonicity, factorial decay at integer arguments.
The logarithmic derivative of its Laplace transform for \(u>0\)
is \(-(1-e^{-u})/u\), by the integral identity. Its asymptotic
\(1/u\) at infinity fixes the constant by the standard integral
for Euler's constant. Integrate \(-\rho'(w+1)\) for the second
identity.

Put \(K(v)=\wh W(s_v)\) and \(V_W=\QF(K,K)\).
On the \(w\)-line define \(\Lambda_y\) by pushing forward
\[
        \frac{B_y^2}{\log y}|T_y^+(W,z)|^2\,\frac{dz}{z^2}
                      \quad\text{under}\quad w=\log z/\log y.
\]
It is supported in \(w\ge-\log A_0/\log y\). For \(u>0\)
its Laplace transform equals \(I_y^+(W,u)\). Hence
\begin{equation}\label{eq:energymeasure}
                  \Lambda_y\longrightarrow V_W\rho(w)\,dw
                     \quad\text{vaguely in probability}.
\end{equation}
To see this directly, weight both measures by \(e^{-w}\) and
map \(w\) to \(e^{-w}\) in \([0,2]\) for large \(y\).
Lemma~\ref{lem:integrals} and \eqref{eq:dick} give convergence
of all moments of these finite measures, including order zero,
in probability. Uniform polynomial approximation gives weak
convergence in probability. On every bounded \(w\)-interval one
can undo the weight. The limit has no atoms, so restrictions
to fixed bounded intervals converge as well.

\subsection{Smoothing with the cutoff fixed}

For fixed \(\epsilon,\delta\) let \(V_X^{a,b}\) be the contribution
of a band to the sum of the predictable conditional variances in
\eqref{eq:truncate}. Thus
\begin{equation}\label{eq:bracketint}
 \begin{split}
 V_X^{a,b}
 &=\frac{B_X^2}{X}\sum_{X^a<p\le X^b}
                      |T_{X^a}^+(W,X/p)|^2\\
 &=\frac{B_X^2}{X}\int_{X^a}^{X^b}
           |T_{X^a}^+(W,X/t)|^2\,\frac{dt}{\log t}+o_{L^1}(1).
 \end{split}
\end{equation}
We justify the replacement in the second line. Use the same
average on \([p,p(1+\Delta)]\) as in \eqref{eq:smooth}, with
\(\Delta=L^{-10}\). The expected squared norm of the change in
the array after multiplication by \(B_X/\sqrt X\) is
\(O_W(B_X^2(\Delta+X^{-1}+\Delta^2 L))\). The expected squared norm
of the original array is \(O_{W,\epsilon}(B_X^2 L)\), since
\[
  \EE|T_{X^a}^+(W,X/t)|^2\ll_W (X/t)L
                          \quad(X^\epsilon\le t\le X^2(1+\Delta)).
\]
Indeed \(|W(z)|\ll_W\sqrt z\) on its support. Cauchy--Schwarz
therefore allows us to average the squares with \(o(1)\) error
in \(L^1\). Away from the two endpoints by a factor \(1+\Delta\)
the resulting density is
\[
 \sum_{t/(1+\Delta)\le p\le t}\frac{1}{p\Delta}
              =\frac{1+O_\epsilon(\Delta)}{\log t}.
\]
This follows by partial summation from the prime number theorem
with remainder used in Section~\ref{sec:comp}. Endpoint intervals
of relative length \(O(\Delta)\) have density \(O_\epsilon(1/L)\)
and expected normalized cost \(O_{W,\epsilon}(B_X^2\Delta)\).
These bounds prove \eqref{eq:bracketint}. In fact for any
fixed \(J>0\), taking \(\Delta=L^{-K}\) with \(K>2J+6\)
gives an error \(O_{W,\epsilon,J}(L^{-J})\) in \(L^1\).

Set \(z=X/t\), \(y=X^a\). The integral in \eqref{eq:bracketint}
with its prefactor becomes
\[
       \frac{B_X^2}{B_y^2}\,a
        \int_{[(1-b)/a,(1-a)/a]}\frac{\Lambda_y(dw)}{1-aw}.
\]
The denominator is at least \(a\). Thus by \eqref{eq:energymeasure}
the sum over the finitely many bands converges in probability to
\begin{equation}\label{eq:constant}
 C_{\epsilon,\delta}V_W,\qquad
 C_{\epsilon,\delta}=
     \sum_{[a,b]}\int_a^b\rho((1-v)/a)\,\frac{dv}{v}.
\end{equation}
For fixed \(\epsilon\), refining the partition gives
\(\int_\epsilon^1\rho((1-v)/v)\,dv/v\), by bounded convergence.
This tends to one by the second identity of \eqref{eq:dick}.

\subsection{A real martingale limit}

Write \eqref{eq:truncate} as \(\sum_p f(p)c_p\).
For \(p\le A_0 X\), \(c_p\) is a polynomial in the preceding
signs of degree \(O_W(L/\ell)\). Indeed an integer up to \(A_0 X\)
with \(k\) distinct prime factors is at least \(k!\).
Consequently
\begin{equation}\label{eq:fourth}
       \sum_{p>X^\epsilon}\EE c_p^4
            \le X^{o(1)}\sum_{p>X^\epsilon}p^{-2}=o(1).
\end{equation}
Here \(\EE c_p^2\ll_W B_X^2L/p\) as above, and the bound on the
fourth moment follows by iterating
\(\EE_\pm |a\pm b|^4\le(|a|^2+3|b|^2)^2\) and Minkowski.
More generally, for a real Walsh polynomial \(\sum_A a_A f_A\),
where \(f_A=\prod_{p\in A}f(p)\),
\begin{equation}\label{eq:walsh}
 \left\|\sum_A a_A f_A\right\|_{2k}^2
                      \le\sum_A(2k-1)^{|A|}|a_A|^2.
\end{equation}
The one-sign estimate follows by binomial expansion, since
\(\binom{2k}{2j}/\binom{k}{j}\) is the product of the first
\(j\) decreasing odd factors starting at \(2k-1\), divided by
the first \(j\) positive odd factors. Apply Minkowski in \(L^k\)
to the two squared terms and iterate over the signs.

Here is a direct proof of the stable limit in this setting.
Put \(V=C_{\epsilon,\delta}V_W\). For \(H>0\) stop the sum
just before adding the first term that would make
\(\sum c_p^2>H\). Call the stopped sum \(S'\) and its stopped
variance \(V'\). By \eqref{eq:constant} and \eqref{eq:fourth},
\(V'\toP V\wedge H\), since the largest coefficient tends to
zero in probability. For \(t\in\R\) the process obtained by
multiplying the stopped factors
\[
                 \exp\{itf(p)c_p+t^2c_p^2/2\}
\]
has modulus at most \(e^{t^2H/2}\). The conditional expectation
of each included factor differs from one by \(O_{H,t}(c_p^4)\),
by the expansion of the cosine. Telescoping and
\eqref{eq:fourth} show that
\(\EE[U\exp(itS'+t^2 V'/2)]\to\EE U\)
for any bounded function \(U\) of finitely many signs, since
the sum starts after those primes for large \(X\). By approximation
in \(L^1\) this holds for every bounded sign-measurable \(U\).
Take \(U=U_0\exp(-t^2(V\wedge H)/2)\) and replace \(V'\)
by its limit inside the bounded exponential. This gives
\[
     \EE[U_0 e^{itS'}]\ \longrightarrow\
             \EE[U_0 e^{-t^2(V\wedge H)/2}].
\]
The probability of stopping has upper limit at most
\(\PP(V\ge H)\). Let \(H\to\infty\), then use
\eqref{eq:truncerror} and \eqref{eq:constant} to remove
\(\delta\) and \(\epsilon\) in this order. Thus
\begin{equation}\label{eq:stable}
    \lim_{X\to\infty}\EE[U_0 e^{itS_X(W)}]
                       =\EE[U_0 e^{-t^2 V_W/2}].
\end{equation}
All real linear combinations of finitely many coordinates in
\eqref{eq:processes} before interpolation have this form.
Interpolation at fixed positive times changes each by
\(O_{a,T}(B_X/\sqrt X)\). This proves the joint
finite-dimensional assertion of Theorem~\ref{th:signs}.

We also have
\begin{equation}\label{eq:base}
                 \sup_{X\ge e^e}\EE |S_X(W)|^{2q}<\infty
                              \qquad(0<q<1/2).
\end{equation}
Indeed use any one fixed partition. Its bracket has bounded
\(q\)-moment by \eqref{eq:bracketint}, since on the bounded
interval of \(w\) the integral is bounded by a constant times
\(I_y^+(W,1)\). Apply \eqref{eq:goodlambda} and the two estimates
of Section~\ref{sec:bands}.

\section{From geometric grids to paths}\label{sec:path}

On \(1\le t\le2\) temporarily put \(B=B_X\) and define
\[
 P_X(t)=\frac{B}{\sqrt X}R(tX),\qquad
 Q_X(t)=\frac{B}{\sqrt{tX}}E(tX),\qquad
 U_X(t)=B A(tX).
\]
Also use \(P_X\) for the corresponding complex process with the
Steinhaus sum. We first keep the integer cutoffs without
interpolation. In interpolated expressions for \(Q_X\) we apply
\(t^{-1/2}\) to the interpolated numerator. This factor ensures that
a difference across \(t,e^h t\) uses the middle weight of
\eqref{eq:increments}, up to a bounded scalar. The difference
for \(U_X\) uses the last weight, again up to a bounded scalar.

\begin{prop}\label{prop:path}
For \(0\le\alpha<1/2\) and \(0<r<2\), the \(\Cc^\alpha([1,2])\)
norms of the interpolated functions
\[
              P_X,\qquad Q_X-Q_X(1),\qquad U_X-U_X(1)
\]
have bounded \(r\)-moments uniformly in \(X\ge e^e\).
For \(r=2\) the same holds with \(B=1\).
\end{prop}
\begin{proof}
Use a grid \(t_{i,j}=2^{i/2^j}\), \(0\le i\le2^j\), with
\(h=2^{-j}\log 2\). Write \(D_j(F)\) for the largest adjacent
difference in modulus of \(F\) on this grid.
For a continuous function \(F\) and \(0\le\alpha<1\) one has
\begin{equation}\label{eq:chain}
 \|F-F(1)\|_\alpha\ll_\alpha\sum_{j\ge0}2^{j\alpha}D_j(F).
\end{equation}
In logarithmic time this follows by approximating the two points
from below on successive dyadic grids, starting where their
distance is between one half and one mesh. The initial comparison
costs at most two adjacent differences, and each refinement adds
at most two more at the new level. The change back to \(t\) is
bi-Lipschitz.

Increase \(r<2\) to \(2q\) sufficiently close to two, with
\(1/2<q<1\). In the case \(B=1,r=2\) set \(q=1\).
Choose \(\eta>0\) so that
\(\beta=1-1/(2q)-\eta>\alpha\).

\subsection{Grids with at most a power of \texorpdfstring{\(\log X\)}{log X} points}

Fix a large constant \(A_1\) to be chosen. For \(h\ge L^{-A_1}\)
we claim
\begin{equation}\label{eq:coarse}
 \|D_j(F)\|_{2q}\ll_{q,\eta,A_1}
        \sqrt{j+1}\,(h^\beta+L^{-2A_1}),\qquad
        F=P_X,Q_X,U_X .
\end{equation}
Start with the unmodified step sums as above. Split the largest
prime into ranges \(Y<p\le Y^2\) with \(Y=X^{1/(2u)}\),
starting at \(u=1/2\) and doubling as in Section~\ref{sec:bands}.
Restrict to \(p\le 4X\). If its exponent is one, apply
\eqref{eq:range} on the whole grid, with \(D=2^j\le L^{A_1}\)
and \(J=3A_1+2\). The coefficients are exactly those with
the kernel \(U_h\) up to the bounded scalar depending on \(x\).
Summing over \(u\) by Minkowski gives the required bound.
The part with all primes \(\le Y_0\) has normalized squared
\(L^2\) norm for each difference
\(O(B^2 e^{-u_0}\log Y_0)\), by \eqref{eq:ultra}, orthogonality
and boundedness of the increment weights, which vanish below
\(1/2\). For the complex model the largest prime above \(Y_0\)
can occur to exponent at least two. There are
\(O(X\sum_{p>Y_0}p^{-2})=O(X/Y_0)\) such integers. Both errors
remain smaller than every inverse power of \(L\) after summing
the squared norms on the grid.
The same proof with \(W_R\) at a single time gives
\(\|P_X(1)\|_{2q}\ll1\).

\subsection{Fine grids and interpolation}

Suppose \(1/X\le h<L^{-A_1}\) with \(A_1\ge2\).
For a difference the unnormalized coefficients \(b_d=U_h(x/d)\)
are uniformly bounded, with \(d\le4X\).
On the support of \(a(d)\),
\begin{equation}\label{eq:massfine}
                  \sum_d |b_d|^2\ll Xh.
\end{equation}
For the ordinary sum and the weighted sum this follows by counting
integers in the interval. For the complete sum consider squarefree
\(d\) at which the floor changes. For each such \(d\) there is
an integer \(d k^2\) in \((x,e^h x]\). The representation is unique,
so there are \(O(Xh)\) such \(d\), and the compensated difference
of the floors is bounded by \(1+e^{h/2}\).
Elsewhere the squared change is \(O(h^2X/d)\), summing to
\(O(h^2XL)\). This proves \eqref{eq:massfine}, including intervals
of length comparable to one.

For every fixed integer \(k\ge2\) and every \(\gamma>0\),
\begin{equation}\label{eq:roughshort}
    \left\|\sum_d a(d)b_d\right\|_{2k}
             \ll_{k,\gamma}\sqrt X\, h^{1/2-\gamma} L^{C_{k,\gamma}} .
\end{equation}
In the real model use \eqref{eq:walsh}. For the complex model
expand the \(k\)-th power of the sum and collect products of the
indices. Orthogonality and Cauchy--Schwarz give
\[
  \left\|\sum_d a(d)b_d\right\|_{2k}^{2k}
     \le\sum_{d_1,\ldots,d_k}\tau_k(d_1\cdots d_k)
                                    \prod_i|b_{d_i}|^2
     \le\left(\sum_d\tau_k(d)|b_d|^2\right)^k ,
\]
where \(\tau_k\) counts ordered factorizations into \(k\) positive
integers. Submultiplicativity follows prime by prime by splitting
a composition of the sum of two exponents. Both \(\tau_k(d)\)
and \((2k-1)^{\omega(d)}\), where \(\omega\) counts distinct prime
factors, have every fixed positive integral moment up to \(4X\)
bounded by \(O(X L^C)\) with \(C\) depending on the order and
on \(k\). Indeed divide by \(d\), multiply by \(4X\), and bound
the resulting Euler product using \(1+O(1/p)\) at each prime.
H\"older with a sufficiently high integral moment, boundedness
of \(b_d\) and \eqref{eq:massfine} prove \eqref{eq:roughshort}.

Taking the maximum over the grid costs \(O(h^{-1/(2k)})\) in
\(L^{2k}\). Choose \(k\) and \(\gamma\) with
\(\beta'=1/2-\gamma-1/(2k)>\alpha\), then \(A_1\) sufficiently
large that
\[
  \sum_{1/X\le h<L^{-A_1}} h^{-\alpha}\|D_j(F)\|_{2q}
       \ll B L^{C_{k,\gamma}-A_1(\beta'-\alpha)}\ll1 .
\]
The cost of replacing step sums by linear interpolations on all
grids \(h\ge1/X\) is \(O(B/\sqrt X)\) per largest difference
on \([1,2]\), summable in \eqref{eq:chain} with total \(o(1)\).
Here for \(Q_X\) one may multiply the interpolated sum by
\(t^{-1/2}\). All the interpolants thus obtained have Lipschitz
constant \(O(B\sqrt X)\), using also the trivial bound for \(E\).
Consequently the remaining grids contribute
\(O_\alpha(B X^{\alpha-1/2})\).
Now \eqref{eq:coarse}, \eqref{eq:chain} and Minkowski finish
the proof.
\end{proof}

\section{Tightness and compensated paths}\label{sec:max}

\subsection{Tightness at positive times and at zero}

On \([1,2]\) Proposition~\ref{prop:path} and \eqref{eq:base} give
uniform bounds on the moments of the norms in
Theorems~\ref{th:signs} and~\ref{th:steinhaus}, in the stated
ranges. Multiplication by \(\sqrt t\) is bounded on each of
the spaces on this interval. A finite number of dilations proves
the same bounds on any compact interval of positive times, since
\(B_X/B_{cX}\to1\) for each fixed \(c>0\).

For an ordinary partial sum, write \(S\) for any of the unscaled
sums \(R,E,\sum_{n\le\cdot}z(n)\), interpolated between successive
integers. For \(a_j=T2^{-j-1}\), \(Y=a_j X\ge e^e\), the process
\(B_X S(tX)/\sqrt X\) on \([a_j,2a_j]\) is a copy of the
corresponding process with parameter \(Y\) on \([1,2]\), using
the same primes, time \(t/a_j\) and factor \(\sqrt{a_j}B_X/B_Y\).
Its \(\alpha\)-norm on the small interval therefore has \(L^r\)
size
\[
              O_{T,\alpha,r}\left(a_j^{1/2-\alpha}B_X/B_Y\right)
\]
in the appropriate moment range. These bounds are summable, also
after raising to the power \(r\) when \(r<1\). Indeed for every
\(\eta>0\), \(B_X/B_Y\ll_{\eta,T}a_j^{-\eta}\), directly from
the definition or by differentiating \(\log B_X\).
The remaining initial segment of length \(O(1/X)\) has
norm \(O(B_X X^{\alpha-1/2})\) by interpolation. The sum of
the local norms bounds the global norm up to a constant by
telescoping across interval endpoints. This proves the claimed
uniform moment bounds on \([0,T]\).

For tightness in exponent \(\alpha\), use the same bounds at an
exponent strictly between \(\alpha\) and \(1/2\) and compactness
of the embedding. The latter follows from uniform compactness
and interpolation of the two H\"older bounds. Tightness also
holds jointly with any bounded variable of the original prime
space. Evaluation on a countable dense set determines the laws
in the separable spaces, so \eqref{eq:stable} and
\cite[Theorem 4.1]{GW}, respectively, identify the limits.
Equivalently the conditionally Gaussian laws on rational times
have continuous versions by the tight limit, and the kernels
at other times agree by continuity in the conditional
\(L^2\) space, by Theorem~\ref{th:nu} or
\cite[Corollary 1.2]{GW}. Taking a slightly larger moment gives
uniform integrability for each claimed moment of the norm.
This finishes the proofs of Theorems~\ref{th:signs}
and~\ref{th:steinhaus}.

\subsection{What remains after matching the endpoint}

There is a stronger estimate for the terms in which the poles
cancel. In the notation of Theorem~\ref{th:maximum}, write
\[
  \mathcal D_X=\|\Ord_X\|_{\alpha,[0,T]}
    +\|\Ext_X(t)-\sqrt t\,\ES_X\|_{\alpha,[0,T]}
    +\|\Wt_X(t)-\ES_X\|_{\alpha,[a,T]}.
\]
We claim that
\begin{equation}\label{eq:oscillations}
    \|\mathcal D_X\|_r\ll_{a,T,\alpha,r}1\quad(0<r<2),
           \qquad \|\mathcal D_X\|_2\ll_{a,T,\alpha} B_X .
\end{equation}
We can increase \(r<2\) to exceed one. For clarity enlarge \(T\)
to at least two and decrease \(a\) to at most one.
On \([a,T]\) use Proposition~\ref{prop:path} on finitely many
dilated intervals and telescope. The use of \(\ES_X\) rather
than the interpolated endpoint costs \(O(B_X/\sqrt X)\).
To pass from \(\AS_X\) to \(\ES_X\) apply
Proposition~\ref{prop:range} to the single weight \(W_A-W_E\)
with zero square-root coefficient. As for \(P_X(1)\) in
Section~\ref{sec:path}, summing the prime ranges and using
\eqref{eq:ultra} gives the required moment bounds.

For the complete sum near zero put \(a_j=2^{-j-1}\) and
\(Q(t)=\Ext_X(t)/\sqrt t\). On \([a_j,2a_j]\) with
\(Y=a_jX\ge e^e\), the \(\alpha\)-norm of
\(Q(a_j u)-Q(2a_j)\) in \(1\le u\le2\) has \(L^r\) size
\(O(B_X/B_Y)\) by Proposition~\ref{prop:path}.
The constant \(Q(2a_j)-\ES_X\) costs at most
\(O((1+j)B_X/B_Y)\) by summing the earlier differences.
Multiplying by \(\sqrt{a_j u}\) and reverting to the \(t\)-norm
gives
\[
     O_{r,\alpha}\big((1+j)a_j^{1/2-\alpha}B_X/B_Y\big).
\]
For \(r=2\) the same argument gives the bound with \(B_X\)
instead of \(B_X/B_Y\). These estimates are summable. On the
remaining interval of length \(O(1/X)\), interpolation and
\(\|\ES_X\|_2\ll B_X\sqrt{\log X}\) give a cost
\(O(B_X X^{\alpha-1/2}\sqrt{\log X})\). This proves
\eqref{eq:oscillations}, using the previous dyadic argument
for \(\Ord_X\), also with \(B=1\) when \(r=2\).

In particular, returning to the original step sums, whose
uniform distance from their interpolants is at most one before
normalization, we get
\begin{equation}\label{eq:maxcomp}
 \left\|\sup_{0\le x\le X}
        \left|E(x)-\sqrt{x/X}\,E(X)\right|\right\|_2
                          \ll\sqrt X .
\end{equation}
We use \eqref{eq:oscillations} and \eqref{eq:maxcomp} in
Section~\ref{sec:powers} after estimating the tails.

\section{A level reached before the last scale}\label{sec:profile}

For a nonnegative random variable \(V\) and a real \(b\) write
\[
           \lmin_b(V)=\EE\min(1,e^{-2b}V).
\]
This functional is subadditive and increases when \(V\) is
replaced by a conditional expectation. Multiplying \(V\) by a
fixed positive constant changes the answer by at most fixed
factors. Also \(\lmin_b(V)\asymp\EE\Ph(e^{-2b}V)\), the form
suited to Lemma~\ref{lem:compare}.

Throughout Sections~\ref{sec:profile}--\ref{sec:tails} take
\(0<\epsilon<1/4\), \(\ell\) sufficiently large and
\begin{equation}\label{eq:rangeb}
                    0\le b\le(3/2-\epsilon)\ell .
\end{equation}
We use two properties of \eqref{eq:profile}. In this range,
on either open piece,
\begin{equation}\label{eq:derivatives}
 -2+\epsilon/2\le\partial_b\log\Tail_\ell(b)\le-1/2,
       \qquad |\partial_\ell\log\Tail_\ell(b)|\ll1.
\end{equation}
Indeed on the upper piece the power factor is
\(\sqrt\ell\,(b-\ell/2+\sqrt\ell)^{a-1}\). Its logarithmic
derivatives are \(O(\ell^{-1/2}+\ell^{-1}\log\ell)\), and the
derivative in \(b\) of the exponential's logarithm is
\(-b/\ell-1/2\). The lower piece follows by direct differentiation.
Continuity allows integration across the join. We may use the
same bounds with a smaller margin when changing arguments by
bounded amounts.

\subsection{The common motion}

The common path below is motivated by the branching model
in \cite[\S1.3.2 and Figure 1]{AGH}. We will count all visits
to an interval near the prescribed level and control their
overlaps. Let \(W_k\) be standard real Brownian motion, evaluated at times
\(0\le k\le\ell\). Set
\[
 a_k=\left(\frac{\ell}{1+\ell-k}\right)^{1/4},\qquad
          V_k=a_k^2\exp(2W_k-k)H_k .
\]
The nonnegative variables \(H_k\) are independent of the motion,
and for some \(c_0>0\) satisfy
\begin{equation}\label{eq:decorations}
      \PP(H_k\ge c_0)\ge c_0,\qquad
      \sup_k\EE H_k^q\ll_q1\quad(0<q<1).
\end{equation}
No independence between the \(H_k\)'s is needed.
All bounds below may depend on these constants.

\begin{lem}\label{lem:walk}
For a fixed even positive integer \(k_0\),
\begin{align}
  \sum_{0\le k\le\ell}\lmin_b(V_k)+\lmin_b(V_\ell)
                        &\ll_\epsilon\Tail_\ell(b),\label{eq:wup}\\
 \lmin_b\left(\sum_{\substack{k_0\le k\le\ell\\ k\ {\rm even}}}V_k\right)
                        &\gg_{\epsilon,k_0}\Tail_\ell(b).\label{eq:wlo}
\end{align}
The sums are over integers. The extra term on the first line
allows a single observation at the exact final time. Only the
moment bound in \eqref{eq:decorations} is needed for the upper
estimate.
\end{lem}
\begin{proof}
Put \(c=3/2-\epsilon/2\), \(b_k=b-\log a_k\).
For \(1\le k\le\ell\), \(k\ge b/c\), write
\[
        g_k=k^{-1/2}\exp\left(-\frac{(b_k+k/2)^2}{2k}\right).
\]
The density of \(W_k-k/2\) at \(b_k+x\) is
\[
       (2\pi)^{-1/2}g_k\exp(-d_k x-x^2/(2k)),
            \qquad d_k=b_k/k+1/2\in[1/4,c+1/2].
\]
Here \(0\le\log a_k\le k/4\).
Take \(q<1\) with \(2q>c+1/2\).
For \(x\ge0\) pay one in the truncation, and for \(x<0\)
pay \(O_q(e^{2qx})\) by \eqref{eq:decorations}. Integration gives
\(\lmin_b(V_k)\ll_\epsilon g_k\).

For the lower bound count the indices of \eqref{eq:wlo} with
\(k\ge b/c\) at which \(0\le W_k-k/2-b_k\le1\) and \(H_k\ge c_0\).
Each has probability \(\asymp_\epsilon g_k\). Given such a passage,
a second one at \(j>k\) requires
\[
             W_j-W_k\ge(j-k)/2+b_j-b_k-1\ge(j-k)/4-1,
\]
since the derivative of \(\log a_k\) is at most \(1/4\).
The conditional probability is \(O(e^{-c_1(j-k)})\) for an
absolute \(c_1>0\), by independence of the Brownian increment.
The second moment of the count is therefore at most a constant
times its mean. Cauchy--Schwarz bounds the probability of at
least one passage from below by a constant times that mean.
On this event at least one summand is \(\ge c_0 e^{2b}\).

For \(0\le k<b/c\) we have \(a_k\ll_\epsilon1\) by
\eqref{eq:rangeb}. With \(r=c+1/2<2\), the bound by the
\(r/2\) moment gives a total
\[
  \ll_\epsilon\sum_{0\le k<b/c}e^{-rb+r(r-1)k/2}
  \ll_\epsilon e^{-J(c)b},\qquad J(w)=\frac{(w+1/2)^2}{2w}.
\]
Time zero when \(b=0\) costs at most one.
Since \(J\) increases strictly for \(w>1/2\), \(J(1/2)=1\)
and \(b/\ell\le c-\epsilon/2\), this bound is
\(O_\epsilon(\Tail_\ell(b))\). On the upper piece the exponential
in \eqref{eq:profile} is \(e^{-J(b/\ell)b}\), and \(b\ge\ell/2\)
absorbs any fixed power of \(\ell\) in the comparison.

\subsection{Summing the passage costs}

It remains to show that the sum of \(g_k\) for
\(\max(1,b/c)\le k\le\ell\) has order \(\Tail_\ell(b)\).
The upper bound includes the exact endpoint and the lower bound
will use only even indices above \(k_0\). Put
\[
         F(k)=\frac{(b+k/2)^2}{2k}
                =b+\frac{(k-2b)^2}{8k}.
\]
Since \(\log^2 a_k/k\ll1\) (split at \(\ell/2\)), we have
\begin{equation}\label{eq:gsum}
 g_k\asymp k^{-1/2}e^{-F(k)}
          \left(\frac{\ell}{1+\ell-k}\right)^{(b/k+1/2)/4}.
\end{equation}
For \(b\le\ell/3\) the last factor is bounded up to \(5\ell/6\),
and beyond this the extra cost in \(F(k)-b\) is \(\gg\ell\).
On \(b\le k\le4b\) for \(b\ge1\) the Gaussian sum has width
of order \(\sqrt b\) about \(2b\), cancelling \(k^{-1/2}\).
Outside this interval the additional decay is exponential in
\(k+b\). This gives both bounds for large \(b\), retaining even
indices near \(2b\) for the lower bound. For bounded \(b\) use
one sufficiently large fixed even index.

Now \(b\ge\ell/3\) and \(k\asymp\ell\).
For \(b\le\ell/2\) replace the last exponent in
\eqref{eq:gsum} by \(1/4\). The cost in the logarithm is
\(O(|k-2b|\log\ell/\ell)\), bounded by
\(O(1)+(k-2b)^2/(16k)\). Thus we can use Gaussian bounds
with two different absolute constants in the exponent.
Writing \(j=\ell-k\), \(d=\ell-2b\), the resulting weighted
sum, after removing \(e^{-b}\), has size
\[
 \frac{\ell^{1/4}}{\sqrt\ell}
    \sum_j\frac{\exp(-C(j-d)^2/\ell)}{(1+j)^{1/4}}
       \asymp\left(\frac{\ell}{d+\sqrt\ell}\right)^{1/4}.
\]
Here and below \(C\) can be any fixed positive constant.
For the lower bound use \(d\le j\le d+2\sqrt\ell\).
For the upper bound split into intervals of length \(\sqrt\ell\)
by distance from \(d\). Within distance \(d/2\) when
\(d\ge\sqrt\ell\), the weight is \(O(d^{-1/4})\).
On any interval of length \(\sqrt\ell\) its sum is
\(O(\ell^{3/8})\), and the remaining Gaussian decay absorbs
the cost when \(d>\sqrt\ell\). For \(d\le\sqrt\ell\) the
interval bound alone summed with the Gaussian decay suffices.

Finally suppose \(b\ge\ell/2\). Replace the exponent by \(a\)
of \eqref{eq:profile}, at logarithmic cost \(O(j\log\ell/\ell)\).
The exact identity
\[
   F(k)-F(\ell)=\frac{j(b-\ell/2)(b+\ell/2)}{2\ell^2}
                   +\frac{b^2 j^2}{2k\ell^2}
\]
allows absorption of this cost into half the quadratic plus
a constant. It remains to estimate
\[
 \sum_j (1+j)^{-a}
  \exp\left\{-C\left(\frac{j(b-\ell/2)}{\ell}
                                 +\frac{j^2}{\ell}\right)\right\}
                         \asymp D^{1-a}.
\]
Indeed \(1\ll D\le\sqrt\ell\). Up to \(4D\) the exponential
is bounded below, and the interval contains the requisite
even times as \(b/c\le (1-c_\epsilon)\ell\) for some
\(c_\epsilon>0\). On each successive interval of length \(D\)
the weight sums to \(O(D^{1-a})\) and the exponential decays
at least geometrically in the interval number. The same
bounds allow for one extra endpoint. Multiplying by
\(\ell^{a-1/2}e^{-F(\ell)}\) gives the second line of
\eqref{eq:profile}. This proves the lemma.
\end{proof}

\section{Truncated spectral integrals}\label{sec:annuli}

We now identify the motion in Lemma~\ref{lem:walk} inside a
comparison for the real Euler product. Put
\(\ell=\log\log y\) in this section and recall
\(\delta_y=1/\log y=e^{-\ell}\).
For a fixed \(0<d\le1\) set
\[
        J_y(d)=\int_0^d\frac{\nu_{y,0}(dv)}{v^2+\delta_y^2}.
\]
It suffices to work on positive frequencies by evenness.

\begin{lem}\label{lem:J}
In the range \eqref{eq:rangeb},
\[
  \lmin_b(J_y(d))\asymp_{\epsilon,d}\Tail_\ell(b),
       \qquad
  \lmin_b(B_y^2 F_y(1/2)^2)\ll_\epsilon\Tail_\ell(b).
\]
\end{lem}
\begin{proof}
Partition the positive frequencies up to one into intervals
\([e^{-k-1},e^{-k}]\) for \(0\le k\le\lfloor\ell\rfloor\)
and a remaining interval at zero. Endpoints carry no mass.
Set \(h=e^{-k}\) and write \(v=h x\),
\(e^{-1}\le x\le1\). On this interval
\(dv/(v^2+\delta_y^2)\asymp e^k\,dx\).
Compare the mean-one density \(P^\rk_{y,0}(h x)\) with
\begin{equation}\label{eq:bmodel}
      \exp(2W_k-2k)\,P^{\spn,k}_{y^h,0}(x),
\end{equation}
where the Steinhaus products have independent copies of the
primes for distinct \(k\) and are independent of \(W\).

Here are the covariances entering Lemma~\ref{lem:compare}.
For two points on this interval, by \eqref{eq:smallfreq},
\begin{align*}
 2P_y(h(x-x'))+2P_y(h(x+x'))
         &=2P_{y^h}(x-x')+4k+O(1).
\end{align*}
Indeed \(x+x'\) is bounded away from zero, and \(h\ge\delta_y\).
For \(j\ge k+2\) the sum and the difference of frequencies in
the two intervals have modulus \(\asymp e^{-k}\). Thus the
linear covariance is \(4k+O(1)\), that is,
\(4\min(j,k)+O(1)\). This calculation holds on every pair in
a union of intervals with indices of one parity. Arbitrarily
close points across adjacent intervals are the reason for
this restriction.

For precision, in \eqref{eq:bmodel} realize the exponential
at integer \(k\) as the limit of the first \(k n\) factors
\(1+2\varepsilon_i/\sqrt n\) with independent fair signs
\(\varepsilon_i\), using the same sequence for all \(k\).
The finite-dimensional convergence follows by taking logarithms
and applying the ordinary central limit theorem to each block
of \(n\) signs. Their linear covariance is \(4\min(j,k)\).
For \(n\ge16\) their cubic cost is \(O(\ell/\sqrt n)\).
At a prime put the whole vector of independent Steinhaus factors
into one factor of the comparison. The bounds on each coordinate
are absolute and the prime cubic cost is \(O(\sum_p p^{-6/5})\).
Use \eqref{eq:truncatecomp} and then take \(n\to\infty\)
at fixed \(y\). Boundedness and continuity of \(\Ph\) suffice.
This construction works also for a single real time \(k\)
by taking \(\lfloor kn\rfloor\) factors.

It follows that \(\lmin_b\) of the mass of such a union is,
up to absolute factors, \(\lmin_b\) of a sum of the \(V_k\)
in Lemma~\ref{lem:walk}, with
\begin{equation}\label{eq:shortmass}
        H_k=(1+\ell-k)^{1/2}
                \int_{e^{-1}}^1 P^{\spn,k}_{y^h,0}(x)\,dx .
\end{equation}
Indeed \(e^k\) from the weight, \(e^{-2k}\) from the common
motion and \(B_y^2=\sqrt\ell\) give exactly \(e^{-k}a_k^2\)
after extracting \(H_k\). Estimate \eqref{eq:harper} gives
its moment bounds for large \(\ell-k\).
For the lower bound in \eqref{eq:decorations} use convergence
to a mass of full support as the new cutoff tends to infinity,
by \cite[Theorem 1.1]{GW} and Section~\ref{sec:measure}.
At bounded cutoffs the finitely many normalized factors are
bounded above and bounded away from zero.

For a lower bound retain just the even intervals starting at
a fixed \(k_0\) with \(e^{-k_0}\le d\), and apply \eqref{eq:wlo}.
For the upper bound use subadditivity and \eqref{eq:wup}.
The remaining central interval can be enlarged to
\([0,e^{-\lfloor\ell\rfloor}]\) and treated separately with
\(k=\lfloor\ell\rfloor\). Throughout it the covariance is
\(4k+O(1)\), including on the diagonal, so a common motion
alone gives the required upper comparison there.

Finally at the single point zero the linear covariance is
\(4\ell+O(1)\), and \(\EE F_y(1/2)^2\asymp e^\ell\).
Thus the second assertion of the lemma follows by the same
comparison at time \(\ell\) with \(H_\ell=1\).
\end{proof}

\subsection{Moving the Mellin line}

Let \(W=W_E\) or \(W_A\). For \(u=-1\) put \(v_0=1\),
and for \(u\ge1\) put \(v_0=u\). Define
\[
             y'=y^{1/v_0},\quad
             \ell'=\ell-\log v_0,\quad b'=b+\tfrac12\log v_0 .
\]

\begin{prop}\label{prop:shift}
For \(u=-1\) or \(u\ge1\) and \(0\le b'\le(3/2-\epsilon)\ell'\),
\begin{equation}\label{eq:shifttrunc}
           \lmin_b(I_y^\pm(W,u))\asymp_\epsilon\Tail_{\ell'}(b')
\end{equation}
with the sign of \(u\) on the left. The constants are independent
of \(u\) provided \(\ell'\) is sufficiently large in terms of
\(\epsilon\) and \(\ell'\ge\ell/2\).
\end{prop}
\begin{proof}
For \(u\ge1\), replacing the normalized product at the shifted
abscissa by the unshifted one at \(y'\) costs a bounded linear
covariance difference, uniformly on the whole line. Indeed
\[
       \sum_{p\le y'}\frac{\log p}{p\log y'}
                 +\sum_{p>y'}p^{-1-1/\log y'}\ll1
\]
by partial summation. The same estimate on the logarithm of
the mean product gives
\(\EE|F_y(\sigma_y(u))|^2\asymp\log y'\).
For \(u=-1\) these conclusions hold by the bounded-shift
estimates of Sections~\ref{sec:comp} and~\ref{sec:weights}.

In \eqref{eq:parseval} the factor outside the integral is
therefore comparable to \(1/v_0\), and \(B_y^2/B_{y'}^2\asymp1\).
For a small absolute \(d>0\), on \(|v|\le d\),
\[
         |\wh W(\sigma_y(u)+iv)|^2
               \asymp (v^2+\delta_{y'}^2)^{-1}
\]
by the simple pole of residue one in \eqref{eq:mellin}.
Apply \eqref{eq:truncatecomp} to this part and use
Lemma~\ref{lem:J} at \(y',b'\). On \(|v|>d\) the integral,
before the factor \(1/v_0\), has bounded \(3/4\) moment by
\eqref{eq:comp}, \eqref{eq:unit} and \eqref{eq:transform}.
The last bound depends only on the distance of the abscissa
from \(1/2\), which is \(1/(2\log y')\).
This part costs \(O(e^{-3b'/2})=O(\Tail_{\ell'}(b'))\) since
\(J(3/2)=4/3\) in the notation of Lemma~\ref{lem:walk}.
\end{proof}

\section{From spectral costs to large values of the sums}\label{sec:tails}

We prove Theorem~\ref{th:tail}. Return to \(L=\log X\),
\(\ell=\log\log X\), and take \(W=W_E\) or \(W_A\), so that
\(Z_X=S_X(W)\). Both have \(c(W)=1\). In the whole range
\eqref{eq:rangeb}, \(\Tail_\ell(b)\gg L^{-3}\) for large \(X\),
directly from \eqref{eq:profile}. This will make the errors of
smoothing harmless.

\subsection{An upper bound by stopping}

Use the identity
\begin{equation}\label{eq:point}
       Z_X=B_X F_X(1/2)+\frac{B_X}{\sqrt X}T_X^-(W,X).
\end{equation}
The first term costs \(O_\epsilon(\Tail_\ell(b))\) in
probability at threshold \(e^b/3\), by Lemma~\ref{lem:J}.
For the second, group the squarefree integers by their largest
prime as in Section~\ref{sec:bands}. Keep the ranges
\(Y<p\le Y^2\), \(Y=X^{1/(2s)}\), with \(s\) starting at one
and doubling until the remaining cutoff is \(Y_0=X^{1/u_0}\)
of \eqref{eq:ultra}. That remaining part, including \(d=1\),
has normalized second moment smaller than every inverse power
of \(L\) by \eqref{eq:ultra}.

For the martingale sum \(M\) over the retained primes, with
normalized squared coefficients summing to \(V\), we have
\[
           \PP(|M|>e^b/3)\le 10\lmin_b(V).
\]
Indeed stop just before the accumulated sum of squared
coefficients would exceed \(e^{2b}\). The stopped sum has
second moment at most \(\EE\min(V,e^{2b})\), and the probability
of stopping is at most \(\lmin_b(V)\).

Write \(V_s\) for the corresponding part of \(V\) on one range.
By \eqref{eq:common}--\eqref{eq:mainv}, taking \(K=20\) and
using conditional Jensen's inequality for the truncation,
\begin{equation}\label{eq:onerange}
             \lmin_b(V_s)\ll L^{-10}+
                                \lmin_{b+s}(I_Y^-(W,-1)).
\end{equation}
Here \(B_X/B_Y\ll1\). Put \(\ell'=\log\log Y=\ell-\log(2s)\).
When \(b+s\le(3/2-\epsilon/2)\ell'\), Proposition~\ref{prop:shift}
and \eqref{eq:derivatives} give
\[
        \lmin_{b+s}(I_Y^-(W,-1))
              \ll_\epsilon (2s)^C e^{-s/2}\Tail_\ell(b).
\]
The right sides sum to \(O_\epsilon(\Tail_\ell(b))\).

In the complementary ranges use \(\EE I_Y^-(W,-1)\ll\sqrt\ell e^\ell\),
by \eqref{eq:parseval} and integration of the squared pole.
Thus we pay \(O(\sqrt\ell\exp(\ell-2b-2s))\). To compare, put
\(d=3\ell/2-b\ge\epsilon\ell\). In these ranges
\[
                s>d-\epsilon\ell/2-O(\log\ell)\ge 2d/5
\]
for sufficiently large \(X\). On the upper piece of
\eqref{eq:profile}, the difference between \(\ell-2b\) and the
exponent there is \(d^2/(2\ell)\le d/2\le5s/4\). On the lower
piece it is \(\ell-b\le d\), and here \(d\ge\ell\) gives
\(s\ge4d/5\). In either case the cost has an exponential saving
in \(s\gg_\epsilon\ell\) even after the powers of \(\ell\).
This completes the upper bound by subadditivity.

\subsection{A lower bound from the last primes}

Condition on \(\Flt_{X^{2/3}}\). In the squarefree sum the terms
involving a larger prime are linear in the remaining independent
signs. Put \(y=X^{1/3}\). Their conditional variance is
\[
     V=\frac{B_X^2}{X}\sum_{X^{2/3}<p\le X}|T_y^+(W,X/p)|^2,
\]
because \(W\) vanishes below one and \(X/p\le y\).
All other terms are fixed under the conditioning. We first prove
\begin{equation}\label{eq:Vcost}
                    \lmin_b(V)\asymp_\epsilon\Tail_\ell(b).
\end{equation}
Indeed, by the proof of \eqref{eq:bracketint} with \(J=10\)
we may replace the sum by the integral with density \(1/\log t\)
with error \(O(L^{-10})\) in \(L^1\) after normalization.
The coefficient there used cutoff \(X^{2/3}\), which gives the
same sum as \(y\) on this whole range. Since \(\log t\asymp L\),
changing variables to \(z=X/t\) shows that the normalized
integral is between two absolute positive multiples of
\[
       \mathcal J_y=\frac{B_y^2}{\log y}
                    \int_1^y |T_y^+(W,z)|^2\,\frac{dz}{z^2}.
\]
The truncation is Lipschitz with constant \(e^{-2b}\le1\),
so it suffices to prove \eqref{eq:Vcost} for \(\mathcal J_y\).

The next truncation is related to the shifted remainder in
\cite[Proposition 4.3]{AGH}. We need it for a truncated variance
at a prescribed level. For every \(u\ge2\),
\begin{equation}\label{eq:finiteint}
 \mathcal J_y\le e I_y^+(W,1),\qquad
 I_y^+(W,u)\le\mathcal J_y+e^{-u/2}I_y^+(W,u/2).
\end{equation}
These follow by splitting the integrals at \(y\), since they
vanish below one. The first gives the upper bound by
Proposition~\ref{prop:shift}. For the lower bound first take \(u\)
large and fixed, then \(X\) large in terms of \(u,\epsilon\).
Applying the proposition with margin \(\epsilon/2\), followed by
\eqref{eq:derivatives}, gives
\begin{align*}
 \lmin_b(I_y^+(W,u))&\gg_\epsilon u^{-C}\Tail_\ell(b),\\
 \lmin_b(e^{-u/2}I_y^+(W,u/2))
     &=\lmin_{b+u/4}(I_y^+(W,u/2))
         \ll_\epsilon u^C e^{-u/8}\Tail_\ell(b).
\end{align*}
Indeed \(\log\log y=\ell-\log3\), and the effective parameters
change by \(O(\log(2u))\) apart from the extra shift \(u/4\).
The constants here do not depend on \(u\). Subtracting the
second bound from the first using \eqref{eq:finiteint} and
subadditivity proves \eqref{eq:Vcost}.

To remove the truncation, let \(t=e^{2b}\) and \(D>1\).
On each conditioning fibre,
\begin{equation}\label{eq:signcond}
 \min(1,V/(D^2t))\le
     \frac{2}{D^2}\min(1,V/t)+
               12\,\PP(Z_X^2>t\mid\Flt_{X^{2/3}}).
\end{equation}
For \(V\le 2t\) the first term suffices. Otherwise write the
conditional form as \(Z_X=a+\sum c_p f(p)\).
With \(m=a^2+V\) its second moment is \(m\), and its fourth
moment is at most \(a^4+6a^2 V+3V^2\le3m^2\), by expansion.
Since \(t<m/2\), Cauchy--Schwarz gives conditional probability
at least \(1/12\) on the right, proving the inequality.

Take expectations in \eqref{eq:signcond} and apply
\eqref{eq:Vcost} at \(b+\log D\) with margin \(\epsilon/2\),
for \(D\) fixed and \(X\) sufficiently large depending on \(D\).
By \eqref{eq:derivatives},
\[
 12\,\PP(|Z_X|>e^b)\ge
    \big(c_\epsilon D^{-2+\epsilon/4}
                       -C_\epsilon D^{-2}\big)\Tail_\ell(b).
\]
Choose \(D\) sufficiently large depending on \(\epsilon\).
This gives the lower bound.

For fixed \(\lambda\ge1\) the conditional Gaussian limit has no
atoms, since its conditional variance is strictly positive.
Let \(X\to\infty\) in \eqref{eq:firsttail} with one fixed margin.
The constants are independent of \(\lambda\), giving the final
assertion of Theorem~\ref{th:tail}.

\section{Uniform moments and paths with a large endpoint}\label{sec:powers}

\subsection{Uniform upper bounds}

Let \(U_r(\ell)\) denote the right side of the estimate in
Theorem~\ref{th:power}. We first give the upper bound uniformly
for \(1/2\le r\le2\). The proof of Lemma~\ref{lem:J} has the
following moment version, with \(q=r/2\), \(\ell=\log\log y\)
and \(W=W_E\) or \(W_A\),
\begin{equation}\label{eq:powerspec}
       \EE I_y^-(W,-1)^q+\EE(B_y F_y(1/2))^r\ll U_r(\ell).
\end{equation}
For the product at a point use
\begin{equation}\label{eq:tilt}
         \EE F_y(1/2)^r\asymp \exp(r(r-1)\ell/2)
                         \qquad(0\le r\le2)
\end{equation}
by the expansion in Section~\ref{sec:bands}, which is uniform
also in this range. For \(r\le1\) and \(r\ge1/2\),
\(\ell^{r/4} e^{-r(1-r)\ell/2}\ll\min(\ell,1/(1-r))\).

For the integral restrict first to the part \(|v|\le1\)
in \eqref{eq:parseval} and compare each interval from
Lemma~\ref{lem:J} separately using \eqref{eq:comp} with bounded
covariance difference. The approximation by signs used in
\eqref{eq:bmodel} passes to moments of order \(q<1\) by bounded
first moments at fixed \(y\). At \(q=1\) the means agree exactly.
Subadditivity shows that the cost for \(1/2\le r\le3/2\) is
\begin{equation}\label{eq:geometric}
     \ll \sum_{0\le k\le\ell}
         \left(\frac{\ell}{1+\ell-k}\right)^{r/4}
                       \exp(r(r-1)k/2).
\end{equation}
Here the \(3/4\) moment of \eqref{eq:shortmass} suffices.
The central interval is covered by the final term up to an
absolute factor. The part \(|v|>1\) costs \(O(1)\) by its
\(3/4\) moment as in Proposition~\ref{prop:shift}.

For \(r\le1\) and \(k\le\ell/2\) the bound in
\eqref{eq:geometric} is \(O(Y)\) by geometric summation.
The remaining terms cost \(O(\ell e^{-(1-r)\ell/8})=O(Y)\)
by summing the powers. For \(r\ge1\) extract the factor
\(\ell^{r/4}\exp(r(r-1)\ell/2)\). The remaining sum over
\(j=\ell-k\) is
\[
        \sum_{j}(1+j)^{-r/4}e^{-r(r-1)j/2}
                      \ll Y^{1-r/4}\le Y^{3/4}.
\]
Indeed sum up to \(Y\) and then on successive intervals of
length \(Y\). For \(3/2\le r\le2\) we use only the mean of
\(H_k\), giving the extra factor \((1+\ell-k)^{r/4}\) in
\eqref{eq:geometric}. The exponential grows at a rate bounded
away from zero, so the resulting sum still has the required
bound. Off \([-1,1]\) the first moment of the integral is
\(O(\sqrt\ell)\). This proves \eqref{eq:powerspec}.

Apply \eqref{eq:point} and the decomposition into prime ranges
of Section~\ref{sec:tails}. On each range use \eqref{eq:goodlambda}
with \(D=1\), then \eqref{eq:common}--\eqref{eq:mainv} with
conditional Jensen's inequality for the \(r/2\) power.
The constants in \eqref{eq:goodlambda} are bounded uniformly
for \(1/2\le r\le2\) by its proof. Since
\(U_r(\log\log Y')\le U_r(\ell)\) at each smaller prime cutoff
\(Y'=X^{1/(2s)}\), \eqref{eq:powerspec} gives an \(L^r\) bound
\(O(e^{-s}U_r(\ell)^{1/r}+L^{-5})\) for the normalized range.
Use Minkowski for \(r\ge1\) and add the \(r\)-th powers for
\(r<1\). This proves the upper bound for \(1/2\le r\le2\).
For \(0\le r<1/2\) use the bound at \(1/2\) and concavity.

\subsection{Lower bounds on both sides of one}

At orders \(r\le1/2\) the lower bound in \eqref{eq:firsttail}
at \(\lambda=1\) suffices. For \(1/2\le r\le3/2\) use
Theorem~\ref{th:tail} with \(\epsilon=1/8\) in the tail integral,
giving
\begin{equation}\label{eq:powint}
              \EE |Z_X|^r\gg\int_0^{11\ell/8}
                              e^{rb}\Tail_\ell(b)\,db .
\end{equation}
If \(r\le1\), integrate up to \(\ell/3\) to obtain \(\gg Y\).
If \(0\le d=r-1\le 1/\sqrt\ell\), integrate on
\([\ell/2-Y/4,\ell/2]\). There \(dY\le1\), \(Y\ge\sqrt\ell\),
and the result is at least a constant times
\[
            e^{d\ell/2}\ell^{1/4}Y^{3/4}\asymp U_r(\ell),
\]
since \(d^2\ell\le1\) and \(d\log\ell\ll1\).
If \(1/\sqrt\ell\le d\le1/2\), take
\(b=\ell/2+d\ell+w\), \(0\le w\le\sqrt\ell\).
The exponential in \eqref{eq:powint} becomes
\(\exp(rd\ell/2-w^2/(2\ell))\), while \(D\asymp1/d=Y\)
and \(a=r/4+O(1/\sqrt\ell)\) in \eqref{eq:profile}.
The integral on this window is
\[
         \asymp e^{rd\ell/2}\ell^{r/4}Y^{1-r/4}
         \asymp U_r(\ell),
\]
using \(d\log(1/d)\ll1\). This establishes the uniform lower
bound through the transition.

For \(3/2\le r\le2\) a direct positive test suffices. Write
\(F=F_X(1/2)\) and
\[
  w_p=\frac{\EE[f(p)(1+f(p)/\sqrt p)^{r-1}]}
               {\sqrt p\,\EE(1+f(p)/\sqrt p)^{r-1}} .
\]
Then \(0\le w_p\le1/p\), since the ratio of the two weights
at \(+1,-1\) increases with \(r\) and equality in the upper
bound holds at \(r=2\). Expanding the last factor \(F\) gives
\[
   \EE F^r=\EE F^{r-1}\prod_{p\le X}(1+w_p).
\]
For \(Z_X/B_X\), the coefficients of \(g(d)\) at \(d\le X\)
are at least \(1/(2\sqrt d)\), by \(\lfloor x\rfloor\ge x/2\)
for \(x\ge1\). Since the expectations with \(F^{r-1}\) are
nonnegative, it follows that
\[
    \EE[(Z_X/B_X)F^{r-1}]\ge
           \tfrac12\EE F^r\,\PP\left(\prod_{p\le X}p^{I_p}\le X\right),
\]
where the independent indicators \(I_p\) select \(p\) with
probability \(w_p/(1+w_p)\). The probability of no selection
above \(X^{1/4}\) is bounded below by an absolute positive
constant, by Mertens. Independently, the mean logarithm of
the remaining product is at most
\(\sum_{p\le X^{1/4}}(\log p)/p\le(\log X)/3\) for large \(X\).
Markov's inequality gives a uniform positive lower bound.
H\"older's inequality and \eqref{eq:tilt} now yield
\(\EE |Z_X|^r\gg B_X^r\EE F^r\), as required.
This completes the proof of Theorem~\ref{th:power}.

\subsection{The shape of the path}

For \(1\le r\le2\),
\(\|E(X)\|_r\ge\|E(X)\|_1\gg\sqrt X\,\ell^{3/4}\).
The difference between \(\max_{x\le X}|E(x)|\) and \(|E(X)|\)
is bounded by the supremum in \eqref{eq:maxcomp}. Thus the ratio
of their \(L^r\) norms is \(1+O(\ell^{-3/4})\), proving the first
assertion of Theorem~\ref{th:maximum}, uniformly. The same
inequality shows that under the probability measure with
density \(|E(X)|^r/\EE|E(X)|^r\),
\[
 \EE_{\rm weighted}\sup_{0\le t\le1}
         \left|\frac{E(tX)}{E(X)}-\sqrt t\right|^r
                      \longrightarrow0.
\]
The zero denominator has zero weighted probability.

Finally let \(b=\log\lambda\to\infty\) in \eqref{eq:rangeb}.
By the profile, \(e^{-3b/2}=o(\Tail_\ell(b))\), uniformly
in this range as \(b\to\infty\). Indeed on the upper piece
\(J(b/\ell)\le4/3\) and \(b\ge\ell/2\).
By \eqref{eq:oscillations} with \(r=3/2\), the event
\(\mathcal D_X>\eta e^b\) has probability
\(o_\eta(\PP(|Z_X|>e^b))\) for each fixed \(\eta>0\).
The same is true with \(|\ES_X-\AS_X|\) in place of
\(\mathcal D_X\) by its proof. Hence either endpoint can be
used as denominator, and division gives exactly the convergence
in Theorem~\ref{th:maximum}.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, prepared the manuscript
and conducted the literature searches and internal reviews.
It also checked the finite shifted-sign inequality at the end of
Section~\ref{sec:tails} in Lean 4 and ran finite consistency tests.
The analytic results rely on the written proofs. No independent
review is claimed.
\phantomsection

\end{document}